\documentclass[aps,pra,11pt,onecolumn,nofootinbib,tightenlines,superscriptaddress]{revtex4-2}
\usepackage[paperwidth=225mm,paperheight=307mm,centering,hmargin=2.45cm,vmargin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools,bm,graphicx,booktabs,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hypertexnames=false,colorlinks=true,urlcolor=blue,citecolor=blue,linkcolor=blue]{hyperref}
\hypersetup{pdftitle={Error exponents for quantum hypothesis testing with finitely many alternatives},pdfsubject={Research manuscript on Chernoff, Hoeffding and strong converse exponents},pdfauthor={Roberto Rubboli},pdfkeywords={quantum hypothesis testing, multivariate relative entropies, Renyi relative entropy, matrix means, error exponents}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vecop}{\operatorname{vec}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\nn}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\dsc}{E_{\mathrm{sc}}}
\newcommand{\EH}{E_{\mathrm H}}
\newcommand{\dc}{E_{\mathrm C}}
\newcommand{\wt}{\widetilde}
\definecolor{circlezero}{HTML}{6C7D90}
\definecolor{circleone}{HTML}{007F73}
\definecolor{circletwo}{HTML}{C77B2E}
\begin{document}
\title{\Large Error exponents for quantum hypothesis testing with finitely many alternatives}
\author{Roberto Rubboli}
\email{ror@math.ku.dk}
\homepage{https://orcid.org/0000-0002-7914-671X}
\affiliation{Centre for the Mathematics of Quantum Theory (QMATH),
Department of Mathematical Sciences, University of Copenhagen,
Universitetsparken 5, 2100 Copenhagen {\O}, Denmark}
\date{3 January 2027}
\begin{abstract}
We study how well independent copies of a quantum state can be distinguished from a finite family of alternatives using a common measurement.
We characterize the Chernoff, Hoeffding and strong converse error exponents in terms of multivariate R\'enyi relative entropies.
To define these quantities, we use the one-circle complex interpolation construction for multivariate matrix means introduced in \href{https://arxiv.org/abs/2612.50025}{arXiv:2612.50025}.
The resulting extensions of the Petz and sandwiched R\'enyi relative entropies to several reference states retain tensor additivity and data processing.
The strong converse formula optimizes over individual matrix means, whereas the Chernoff and Hoeffding formulas optimize over paths of such means.
For each exponent, we give a qubit example in which replacing two noncommuting alternatives by their weighted Kubo--Ando geometric mean, as in \href{https://arxiv.org/abs/2503.13379}{arXiv:2503.13379}, yields a strict bound even after optimization over the weight.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Quantum hypothesis testing quantifies how well a measurement can distinguish a proposed state from competing descriptions of the same experiment. In many applications the competing description is only known to belong to a specified family. The measurement must then control its error uniformly over that family. Even when the family is finite and each possible state is supplied independently and identically on every copy, noncommutativity can change the optimal asymptotic error rates.

Let $\rho,\sigma_1,\ldots,\sigma_k$ be states on a finite-dimensional Hilbert space, and write $\cA=(\sigma_1,\ldots,\sigma_k)$ for the labeled alternative family. A measurement on $n$ copies is specified by an effect $0\le T_n\le I$. Its outcome corresponding to $T_n$ accepts the null hypothesis $\rho^{\otimes n}$. The type-I error and worst-case type-II error are, respectively,
\begin{align}
 a_n(T_n)&=\Tr\rho^{\otimes n}(I-T_n),&
 b_n(T_n)&=\max_{1\le i\le k}\Tr\sigma_i^{\otimes n}T_n.\label{eq:errors}
\end{align}
Within a block, alternative $i$ supplies $\sigma_i^{\otimes n}$, with the same index on every copy.

We consider three exponents. The Chernoff exponent describes the optimal decay of the sum of errors,
\begin{equation}
 \dc(\rho,\cA)=\lim_{n\to\infty}-\frac1n\log\min_{0\le T_n\le I}\{a_n(T_n)+b_n(T_n)\}.\label{eq:chernoff-def}
\end{equation}
The direct Hoeffding exponent is the best type-I decay rate when the type-II error decays at least at rate $r>0$,
\begin{equation}
 \EH(\rho,\cA,r)=\sup_{\{T_n\}}\left\{\liminf_{n\to\infty}-\frac1n\log a_n(T_n)\ :\
 \liminf_{n\to\infty}-\frac1n\log b_n(T_n)\ge r\right\}.\label{eq:hoeffding-def}
\end{equation}
Replacing $\ge r$ by $>r$ in \eqref{eq:hoeffding-def} defines the strict direct exponent $\EH^>(\rho,\cA,r)$.

With the type-II bound imposed at every block length, the strong converse exponent measures the decay of the optimal probability of accepting the null when it is correct,
\begin{equation}
 \dsc(\rho,\cA,r)=\lim_{n\to\infty}-\frac1n\log\max\left\{\Tr\rho^{\otimes n}T_n\ :\
 0\le T_n\le I,\ b_n(T_n)\le e^{-nr}\right\}.\label{eq:sc-def}
\end{equation}
We use natural logarithms and the convention $-\log0=+\infty$.

The circle framework introduced in arXiv:2612.50025 \cite{CircleMeans2026} represents multivariate matrix means by labeled partitions of the unit circle. For positive definite input states, a prescription $\cP$ assigns $I,\sigma_1,\ldots,\sigma_k$ to arcs whose lengths and arrangement determine a positive matrix $H_{\cP}$. The mass of a label is the total fraction of the circumference carrying it. Section~\ref{sec:circle} defines the circle mean through quadratic minimization and equivalent analytic factorization.

For $0<\alpha<1$, the \emph{multivariate Petz R\'enyi relative entropy} uses prescriptions with identity mass $\alpha$. For $\alpha>1$, the \emph{multivariate sandwiched R\'enyi relative entropy} uses identity mass $1/\alpha$. Their definitions are
\begin{align}
 D^{\cP}_\alpha(\rho\Vert\cA)
 &=\frac1{\alpha-1}\log\Tr\rho^\alpha H_{\cP},\label{eq:intro-direct-div}\\
 \wt D^{\cP}_\alpha(\rho\Vert\cA)
 &=\frac1{\alpha-1}\log\Tr\big(H_{\cP}^{-1/2}\rho H_{\cP}^{-1/2}\big)^\alpha.\label{eq:intro-sc-div}
\end{align}
The identity mass is henceforth implicit in the family and order, including in all optimizations over $\cP$. Each relative entropy has $k+1$ state arguments, with $\cA$ abbreviating the alternatives. Both families are additive under tensor products and obey the data-processing inequality (DPI) when the same quantum channel acts on every input. For one alternative they reduce to the ordinary Petz and sandwiched R\'enyi relative entropies.

The Chernoff and Hoeffding formulas use paths whose points specify an order $\alpha\in[0,1]$ and a circle mean $H_{\cP}$. A path starts at $(1,I)$ and ends at $(0,\sigma_i)$ for some $i$. Between vertices $(\alpha_0,H_0)$ and $(\alpha_1,H_1)$, we interpolate by
\begin{equation}
 \alpha_t=(1-t)\alpha_0+t\alpha_1,\qquad
 H_t=H_0\#_tH_1,\qquad 0\le t\le1,\label{eq:intro-edge}
\end{equation}
where $A\#_tB=A^{1/2}(A^{-1/2}BA^{-1/2})^tA^{1/2}$ is the weighted geometric mean \cite{KuboAndo1980}. Each point retains its prescription. We write $(\alpha,\cP)\in\gamma$ for the point with center $H_{\cP}$ and order $\alpha$. The collection of these paths is $\Gamma$, and $\Gamma_+$ consists of paths whose vertices other than the last have positive order. Edge points are interpreted as limiting circle prescriptions, as explained in Section~\ref{sec:paths}.

The endpoint scores in the direct formulas use $D_0^{\cP}=-\log\Tr H_{\cP}$ for faithful inputs. At order one the weighted expression $(1-\alpha)D_\alpha^{\cP}$ has value zero. These conventions define the endpoint scores without assigning an order-one relative entropy.

\begin{theorem}\label{thm:main}
Let $\rho,\sigma_1,\ldots,\sigma_k$ be positive definite states and $r>0$. Then
\begin{align}
 \dc(\rho,\cA)
 &=\inf_{\gamma\in\Gamma}\max_{(\alpha,\cP)\in\gamma}(1-\alpha)D_\alpha^{\cP}(\rho\Vert\cA),\label{eq:main-C}\\
 \EH(\rho,\cA,r)
 &=\inf_{\gamma\in\Gamma_+}\sup_{\substack{(\alpha,\cP)\in\gamma\\\alpha>0}}
 \frac{1-\alpha}{\alpha}\big[D_\alpha^{\cP}(\rho\Vert\cA)-r\big],\label{eq:main-H}\\
 \dsc(\rho,\cA,r)
 &=\sup_{\alpha>1}\frac{\alpha-1}{\alpha}
 \left[r-\inf_{\cP}\wt D^{\cP}_\alpha(\rho\Vert\cA)\right].\label{eq:main-SC}
\end{align}
In \eqref{eq:main-C}, the maximum includes the endpoints with the conventions just specified. In \eqref{eq:main-H}, the value at $\alpha=1$ is zero. The strong converse identity also holds at $r=0$, where both sides vanish. The strict direct exponent is $\EH^>(\rho,\cA,r)=\lim_{\eta\downarrow0}\EH(\rho,\cA,r+\eta)$. In both direct conventions, replacing the lower limit in the optimized type-I exponent by an upper limit leaves the result unchanged.
\end{theorem}

The limit in \eqref{eq:chernoff-def} is established below. The limit in \eqref{eq:sc-def} follows from supermultiplicativity of the optimal success probability.

The path in \eqref{eq:main-C} determines how the center varies with the order $\alpha$. It can pass through several centers at the same order, and its order need not vary monotonically. For a single alternative every center is $\sigma^{1-\alpha}$ and every path crosses the whole interval $[0,1]$. Thus the path disappears and the two direct formulas become the standard binary Petz expressions. For several noncommuting alternatives the center carries additional information, and varying it independently at each order can give an incorrect exponent even for classical states.

The optimizations range over arbitrary finite prescriptions and paths, with limiting centers allowed. Appendix~\ref{app:computation} describes finite approximations.

We prove the direct formulas by converting the testing error into a homogeneous polynomial approximation problem. Its asymptotic rate is determined by paths through a polynomial hull, whose circle representation yields the stated formulas. The strong converse proof uses asymptotic relative submajorization \cite{BunthVrana2023} and identifies its spectral points through the circle representation of matrix means.

Section~\ref{sec:notation} fixes the notation. Section~\ref{sec:circle} defines the circle quantities and their properties, including their computation without an explicit spectral factor. Section~\ref{sec:cases} reviews the literature and derives the known special cases. Sections~\ref{sec:converse} and \ref{sec:achieve} prove Theorem~\ref{thm:main}. Section~\ref{sec:extensions} treats additional hypotheses and rates. The appendices give the singular-input limits, strict qubit separations and auxiliary facts.

\section{Notation}\label{sec:notation}

All Hilbert spaces are finite-dimensional and complex. We write $\cP(A)$ for the positive semidefinite operators on $A$. Positive definiteness is indicated by $X>0$. The adjoint and the transpose in a fixed orthonormal basis are denoted by $X^\dagger$ and $X^{\mathsf T}$, respectively. All powers of a positive definite operator are defined by the spectral calculus, with $X^z=\exp(z\log X)$ for $z\in\C$. For semidefinite inputs we use the limiting conventions in Appendix~\ref{app:singular}.

For $p\ge1$ the Schatten norm is $\nn X_p=(\Tr|X|^p)^{1/p}$, where $|X|=(X^\dagger X)^{1/2}$, and $\nn X_\infty$ is the operator norm. We use $\nn\cdot_2$ for the Hilbert--Schmidt norm of a matrix and the Euclidean norm of a vector.

A quantum channel is a completely positive map that preserves the trace. We also use completely positive maps that do not increase the trace.

For faithful states we use the Umegaki relative entropy and the Petz and sandwiched R\'enyi relative entropies in the following ranges
\begin{align}
 D(\rho\Vert\sigma)&=\Tr\rho(\log\rho-\log\sigma),\\
 D_\alpha(\rho\Vert\sigma)&=\frac1{\alpha-1}\log\Tr\rho^\alpha\sigma^{1-\alpha},\qquad 0<\alpha<1,\\
 \wt D_\alpha(\rho\Vert\sigma)&=\frac1{\alpha-1}\log\Tr\big(\sigma^{\frac{1-\alpha}{2\alpha}}\rho\sigma^{\frac{1-\alpha}{2\alpha}}\big)^\alpha,\qquad \alpha>1.
\end{align}
These expressions also apply to unnormalized positive operators, as needed when rates are absorbed into the hypotheses. The weighted geometric mean in \eqref{eq:intro-edge} preserves order and respects direct sums, tensor products and simultaneous invertible congruences. It satisfies $A\#_tB\le(1-t)A+tB$.

The circle construction uses the unit disk $\D=\{z\in\C:|z|<1\}$, its boundary $\T=\partial\D$, and normalized arc measure $\dd m(e^{i\theta})=\dd\theta/(2\pi)$. The function spaces and analytic factors entering that construction are defined in Section~\ref{sec:circle}.

We use column vectorization. If $\Omega=\vecop(I)$, then
\begin{equation}
 \vecop(AXB)=(B^{\mathsf T}\otimes A)\vecop(X),\qquad
 \Omega^\dagger(P^{\mathsf T}\otimes Q)\Omega=\Tr PQ.\label{eq:vec}
\end{equation}
Tensor factors are regrouped copy by copy when passing from matrix vectorization to symmetric tensor powers. A polynomial is always holomorphic, and hence is a polynomial in the coordinates without their complex conjugates. Its homogeneous part of degree $n$ is the sum of its monomials of total degree $n$.

\section{Multivariate relative entropies from circle means}\label{sec:circle}

The quantities used in this paper are built from the multivariate matrix means described by the circle framework introduced in arXiv:2612.50025 \cite{CircleMeans2026}. A circle mean combines positive definite matrices into a positive definite matrix. Taking a trace involving this mean and the signal state then gives a scalar relative entropy. We first explain the matrix construction, give its elementary special cases, and only then define the relative entropies.

The resulting matrices are called \emph{circle metrics} in \cite{CircleMeans2026}. Here a metric is the positive matrix specifying an inner product. Indeed, a positive definite matrix $B$ gives $\langle u,v\rangle_B=u^\dagger Bv$ and $\|v\|_B^2=v^\dagger Bv$. Assigning such matrices to points of a circle specifies a family of inner products. Interpolation produces an inner product at the center, represented by another positive matrix. We use \emph{multivariate circle mean} for the function that maps the boundary matrices to this center. These are two descriptions of the circle construction.

\subsection{The prescription and its matrix mean}

Let $B_0,\ldots,B_k$ be positive definite $d\times d$ matrices. A finite labeled circle partition $\cP$ consists of consecutive arcs $J_1,\ldots,J_N$ covering $\T=\{e^{i\theta}:0\le\theta<2\pi\}$, together with a label $\ell_j\in\{0,\ldots,k\}$ for each arc. A label can occur on several arcs. Normalized arc length is $\dd m(e^{i\theta})=\dd\theta/(2\pi)$. Set
\begin{equation}
 W_{\cP}(\xi)=B_{\ell_j}\quad(\xi\in J_j),\qquad
 w_i=\sum_{j:\ell_j=i}m(J_j),\qquad \sum_{i=0}^k w_i=1.\label{eq:boundary}
\end{equation}
The function $W_{\cP}$ is the boundary weight, and $w_i$ is the total mass of label $i$. A prescription records both the masses and their arrangement. Arc endpoints have zero measure.

There is a useful definition of the center through a quadratic minimization. A row-valued function in $H^2_{\rm row}$ has a power series $g(z)=g_0+g_1z+g_2z^2+\cdots$ with $\sum_{j\ge0}\|g_j\|_2^2<\infty$. Its boundary values are interpreted in the mean-square sense. The term \emph{analytic} here means that only nonnegative powers of $z$ occur. For a fixed row $x$, allow the coefficients $g_1,g_2,\ldots$ to vary while keeping $g_0=x$. The row center $R[W]$ is the positive definite matrix determined by
\begin{equation}
 xR[W]x^\dagger=\min_{\substack{g\in H^2_{\rm row}\\g(0)=x}}\int_\T g(\xi)W(\xi)g(\xi)^\dagger\,\dd m(\xi).\label{eq:row-min}
\end{equation}
The integral is a quadratic function of the coefficient rows. One may equivalently take the infimum over polynomials $g(z)=x+g_1z+\cdots+g_mz^m$ of arbitrary degree. Each fixed degree gives a finite positive quadratic minimization. Section~\ref{sec:paths} and Appendix~\ref{app:computation} express it using block matrices and Schur complements. This provides a definition and a computation using matrix analysis alone.

We denote the associated multivariate circle mean by
\begin{equation}
 M_{\cP}(B_0,\ldots,B_k)=R[W_{\cP}].\label{eq:circle-mean}
\end{equation}
In the testing problem we substitute $B_0=I$ and $B_i=\sigma_i$ for $i\ge1$, and write
\begin{equation}
 H_{\cP}=M_{\cP}(I,\sigma_1,\ldots,\sigma_k).\label{eq:center}
\end{equation}
The signal $\rho$ is not one of these boundary labels. Although we abbreviate the alternatives by $\cA$, every prescription retains their indexing, and its mean need not be symmetric in them.

Spectral factorization gives an equivalent description \cite[Lemma 3.5]{CircleMeans2026}. There is a matrix power series $G_{\cP}(z)$, invertible throughout the unit disk, such that $G_{\cP}$ and its inverse are bounded and
\begin{equation}
 W_{\cP}(\xi)=G_{\cP}(\xi)G_{\cP}(\xi)^\dagger\quad\text{for almost every }\xi\in\T,\qquad
 H_{\cP}=G_{\cP}(0)G_{\cP}(0)^\dagger.\label{eq:row-factor}
\end{equation}
The factor is unique up to right multiplication by a constant unitary, which leaves $H_{\cP}$ unchanged. This explains why the full function $G_{\cP}$ appears even though the final expression uses its value only at zero. The boundary equations and the restriction to nonnegative powers determine that value from the complete boundary weight. Taking a separate matrix square root on each arc generally does not give such a power series.

For completeness, substituting $gG_{\cP}$ in \eqref{eq:row-min} makes the integral its squared mean-square norm. Orthogonality of the powers of $\xi$ bounds it below by the squared norm of its constant coefficient $xG_{\cP}(0)$. The choice $g(z)=xG_{\cP}(0)G_{\cP}(z)^{-1}$ attains this bound. This proves the equivalence between the factorization and quadratic definitions.

The column convention instead fixes a column $v$ and defines
\begin{equation}
 v^\dagger C[W]v=\min_{\substack{f\in H^2_{\rm col}\\f(0)=v}}\int_\T f(\xi)^\dagger W(\xi)f(\xi)\,\dd m(\xi).\label{eq:col-min}
\end{equation}
Rows and columns can give different matrices for a noncommuting weight. Throughout the paper an unqualified center means the row center. The two conventions obey
\begin{equation}
 C[W^{-1}]=R[W]^{-1},\qquad C[W(\overline{\cdot})]=R[W].\label{eq:inverse-reflection}
\end{equation}
Here $W(\overline\xi)$ reverses the orientation of the circle and preserves each matrix label.

\subsection{Elementary examples and the circle representation theorem}

For scalar labels $b_0,\ldots,b_k>0$, the center is their weighted geometric mean,
\begin{equation}
 M_{\cP}(b_0,\ldots,b_k)=\exp\left(\sum_{i=0}^k w_i\log b_i\right)=\prod_{i=0}^k b_i^{w_i}.\label{eq:scalar-mean-example}
\end{equation}
For commuting matrix labels, simultaneous diagonalization applies this calculation to every diagonal entry and gives
\begin{equation}
 M_{\cP}(B_0,\ldots,B_k)=\exp\left(\sum_{i=0}^k w_i\log B_i\right).\label{eq:commuting-center}
\end{equation}
Thus commuting labels depend only on their masses.

With just two positive labels $A,B$ of masses $1-t,t$, even without commutativity, the center is
\begin{equation}
 M_{\cP}(A,B)=A\#_tB=A^{1/2}(A^{-1/2}BA^{-1/2})^tA^{1/2}.\label{eq:two-label-mean}
\end{equation}
Indeed, simultaneous congruence by $A^{-1/2}$ changes the labels to $I$ and $A^{-1/2}BA^{-1/2}$. These commute, so the scalar calculation followed by the inverse congruence proves the formula. Thus only the total masses matter for two labels, even if a label occupies several disjoint arcs. With three or more labels the arrangement can affect the answer. In particular, two alternatives together with the identity form a three-label construction.

The matrix-mean representation theorem characterizes the scope of this procedure \cite[Theorem 4.16]{CircleMeans2026}. A positive matrix-valued function of finitely many positive definite inputs, defined in every matrix size, preserves order in each input and respects simultaneous unitary conjugation, direct sums and tensor products exactly when it is a simultaneous locally uniform limit of circle means with those inputs and the identity as labels. Its scalar restriction determines the masses, which may be held fixed in the approximation. These functions are also jointly concave. Homogeneity of degree one allows the identity label to be omitted. In our application the identity has positive mass, so the function of the alternatives alone has degree $1-w_0$.

We also allow limits of prescriptions, with one approximation rule for all input tuples and matrix sizes. This convention also accommodates iterated means and the interpolating edges in our exponent formulas.

\subsection{Structural identities and continuity}\label{sec:center-properties}

The center respects matrix order. For boundary weights $W\le V$ almost everywhere, the row minimum gives $R[W]\le R[V]$. It also respects direct sums and tensor products, as follows by applying these operations to analytic factors,
\begin{equation}
 R[W\oplus V]=R[W]\oplus R[V],\qquad R[W\otimes V]=R[W]\otimes R[V].\label{eq:center-structures}
\end{equation}
In the tensor identity the factors use the same boundary point. Constant invertible congruences satisfy $R[SWS^\dagger]=SR[W]S^\dagger$. Bounds $mI\le W\le MI$ imply $mI\le R[W]\le MI$.

For a positive scalar boundary function $c(\xi)$, bounded above and away from zero, scalar factorization gives
\begin{equation}
 R[cW]=\exp\left(\int_\T\log c\,\dd m\right)R[W].\label{eq:scalar-center}
\end{equation}
Indeed let $g$ be the nonvanishing analytic scalar function with boundary modulus squared $c$ and $g(0)>0$. The factor $gG$ gives the left side, while $g(0)^2=\exp\int\log c\,\dd m$. Replacing label $B_i$ by $a_iB_i$ therefore multiplies the center by $\prod_i a_i^{w_i}$.

For a bounded measurable function $b:\T\to[0,\infty)$, order and \eqref{eq:scalar-center} give the following control of changes in the boundary weight,
\begin{equation}
 e^{-b(\xi)}W(\xi)\le V(\xi)\le e^{b(\xi)}W(\xi)
 \quad\Longrightarrow\quad
 e^{-\int b\,\dd m}R[W]\le R[V]\le e^{\int b\,\dd m}R[W],\label{eq:center-continuity}
\end{equation}
If only an arc set of measure $\eta$ is changed and the finite labels remain in a common positive spectral interval, one may take $\int b\,\dd m=O(\eta)$. Approximation of arc endpoints or finite measurable label sets in measure thus approximates the center. This continuity is used in the path and analytic-disc arguments.

The determinant of a circle mean is the weighted geometric mean of the input determinants,
\begin{equation}
 \det M_{\cP}(B_0,\ldots,B_k)=\prod_{i=0}^k(\det B_i)^{w_i}.\label{eq:center-determinant}
\end{equation}
Apply the mean-value property to the bounded harmonic function $\log|\det G(z)|$, which is well defined since $G$ and $G^{-1}$ are bounded. Its boundary value satisfies $2\log|\det G|=\log\det W$.

\subsection{Multivariate Petz and sandwiched relative entropies}

For $0<\alpha<1$, take a prescription with identity mass $\alpha$ and define the \emph{multivariate Petz R\'enyi relative entropy} by
\begin{equation}
 Q^{\cP}_\alpha(\rho\Vert\cA)=\Tr\rho^\alpha H_{\cP},\qquad
 D^{\cP}_\alpha(\rho\Vert\cA)=\frac{\log Q^{\cP}_\alpha(\rho\Vert\cA)}{\alpha-1}.\label{eq:circle-direct}
\end{equation}
For $\alpha>1$, take a prescription with identity mass $1/\alpha$ and define the \emph{multivariate sandwiched R\'enyi relative entropy} by
\begin{equation}
 \wt Q^{\cP}_\alpha(\rho\Vert\cA)=\Tr(H_{\cP}^{-1/2}\rho H_{\cP}^{-1/2})^\alpha,\qquad
 \wt D^{\cP}_\alpha(\rho\Vert\cA)=\frac{\log\wt Q^{\cP}_\alpha(\rho\Vert\cA)}{\alpha-1}.\label{eq:circle-sand}
\end{equation}
The alternative masses $w_i\ge0$ sum to $1-\alpha$ in \eqref{eq:circle-direct} and $1-1/\alpha$ in \eqref{eq:circle-sand}. The prescription also specifies the placement of these masses around the circle.

For one alternative, \eqref{eq:two-label-mean} gives $H_{\cP}=\sigma^{1-\alpha}$ in the first definition and $H_{\cP}=\sigma^{1-1/\alpha}$ in the second. Consequently the two definitions reduce to the ordinary Petz and sandwiched R\'enyi divergences. With several alternatives they are functions of $k+1$ independently specified states, consisting of the signal and the $k$ references. Each is a relative entropy attached to a prescribed arrangement and order.

Figure~\ref{fig:circle} shows two prescriptions with the same masses and identifies the corresponding orders in the two relative entropy families.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\begin{scope}[xshift=-4.15cm,yshift=.45cm]
 \node[font=\small\bfseries] at (0,1.95) {$\mathcal P_1$};
 \draw[line width=3pt,circlezero] (0:1.35) arc (0:60:1.35);
 \draw[line width=3pt,circleone] (60:1.35) arc (60:180:1.35);
 \draw[line width=3pt,circlezero] (180:1.35) arc (180:240:1.35);
 \draw[line width=3pt,circletwo] (240:1.35) arc (240:360:1.35);
 \foreach \a in {0,60,180,240} {\fill (\a:1.35) circle (.022);}
 \node[circlezero] at (30:1.68) {$I$};
 \node[circleone] at (120:1.68) {$\sigma_1$};
 \node[circlezero] at (210:1.68) {$I$};
 \node[circletwo] at (300:1.68) {$\sigma_2$};
 \node[font=\footnotesize,text=black!70] at (30:1.03) {$1/6$};
 \node[font=\footnotesize,text=black!70] at (120:1.03) {$1/3$};
 \node[font=\footnotesize,text=black!70] at (210:1.03) {$1/6$};
 \node[font=\footnotesize,text=black!70] at (300:1.03) {$1/3$};
 \node at (0,0) {$z=0$};
 \node at (0,-2.00) {$W_{\mathcal P_1}=G_{\mathcal P_1}G_{\mathcal P_1}^{\dagger}\quad\text{on }\T$};
 \draw[->,black!55] (0,-2.22)--(0,-2.50);
 \node[draw=black!30,rounded corners=2pt,inner sep=7pt] at (0,-2.85)
 {$H_{\mathcal P_1}=G_{\mathcal P_1}(0)G_{\mathcal P_1}(0)^\dagger$};
\end{scope}
\begin{scope}[xshift=4.15cm,yshift=.45cm]
 \node[font=\small\bfseries] at (0,1.95) {$\mathcal P_2$};
 \draw[line width=3pt,circlezero] (0:1.35) arc (0:120:1.35);
 \draw[line width=3pt,circleone] (120:1.35) arc (120:240:1.35);
 \draw[line width=3pt,circletwo] (240:1.35) arc (240:360:1.35);
 \foreach \a in {0,120,240} {\fill (\a:1.35) circle (.022);}
 \node[circlezero] at (60:1.68) {$I$};
 \node[circleone] at (180:1.68) {$\sigma_1$};
 \node[circletwo] at (300:1.68) {$\sigma_2$};
 \node[font=\footnotesize,text=black!70] at (60:1.03) {$1/3$};
 \node[font=\footnotesize,text=black!70] at (180:1.03) {$1/3$};
 \node[font=\footnotesize,text=black!70] at (300:1.03) {$1/3$};
 \node at (0,0) {$z=0$};
 \node at (0,-2.00) {$W_{\mathcal P_2}=G_{\mathcal P_2}G_{\mathcal P_2}^{\dagger}\quad\text{on }\T$};
 \draw[->,black!55] (0,-2.22)--(0,-2.50);
 \node[draw=black!30,rounded corners=2pt,inner sep=7pt] at (0,-2.85)
 {$H_{\mathcal P_2}=G_{\mathcal P_2}(0)G_{\mathcal P_2}(0)^\dagger$};
\end{scope}
\node[align=center] at (0,-3.15)
 {Both prescriptions have $w_0=w_1=w_2=1/3$.};
\node[align=center] at (0,-3.65)
 {For noncommuting alternatives, the two centers can differ.};
\draw[black!20] (-7.90,-4.00)--(7.90,-4.00);
\node[align=center] at (0,-4.40)
 {For either $\mathcal P\in\{\mathcal P_1,\mathcal P_2\}$, identity mass $1/3$ gives};
\node[align=center,anchor=north] at (-4.15,-4.95)
 {\textbf{Petz family}\quad $\alpha=1/3$\\[8pt]
 $\displaystyle D_{1/3}^{\cP}(\rho\Vert\cA)
   =-\frac32\log\Tr\rho^{1/3}H_{\cP}$};
\node[align=center,anchor=north] at (4.15,-4.95)
 {\textbf{Sandwiched family}\quad $\alpha=3$\\[8pt]
 $\displaystyle\wt D_{3}^{\cP}(\rho\Vert\cA)
   =\frac12\log\Tr(H_{\cP}^{-1/2}\rho H_{\cP}^{-1/2})^3$};
\end{tikzpicture}
\caption{Two circle prescriptions for $\cA=(\sigma_1,\sigma_2)$, with the normalized length of each arc shown inside the circle. In $\mathcal P_1$, the identity occupies two arcs of mass $1/6$ each. In $\mathcal P_2$, it occupies one arc of mass $1/3$. A repeated label represents the same matrix on each occurrence. Both prescriptions have the same label masses and use the same factorization and center construction. Their relative entropies therefore have the specific orders $1/3$ and $3$ shown in the figure. The signal $\rho$ enters only after the circle mean has been constructed.}\label{fig:circle}
\end{figure}

The overlap in \eqref{eq:circle-direct} has separate scalar degrees $\alpha,w_1,\ldots,w_k$, summing to one, and is an instance of the multivariate trace laws \cite[Definition 3.8 and Theorems 3.9--3.10]{CircleMeans2026}. Section~7 of that work explicitly takes a circle mean $K$ on $I,\sigma_1^{-1},\ldots,\sigma_k^{-1}$ with all masses $1/(k+1)$ and constructs the additive channel-monotone quantity
\begin{equation}
 \frac1k\log\Tr(K^{1/2}\rho K^{1/2})^{k+1}.\label{eq:circle-multireference}
\end{equation}
By \eqref{eq:inverse-reflection}, $K^{-1}$ is the positive-reference circle mean for the reflected prescription. Thus \eqref{eq:circle-multireference} is precisely the equal-mass, order-$k+1$ member of \eqref{eq:circle-sand}. Arbitrary orders and masses use the same weighted-norm interpolation described in Appendix~B.1 of \cite{CircleMeans2026}. We regard these families as multivariate relative entropies built from the multivariate circle means of arXiv:2612.50025. The operational exponent characterizations studied here are a further question beyond defining these relative entropies and proving their data processing.

\begin{proposition}\label{prop:circle-laws}
For faithful inputs and a fixed prescription the circle relative entropies are additive under tensor products and obey DPI under the simultaneous application of any channel to all inputs. Explicitly, for every completely positive trace-preserving map $\Phi$,
\begin{align}
 D^{\cP}_\alpha(\Phi(\rho)\Vert\Phi(\sigma_1),\ldots,\Phi(\sigma_k))
 &\le D^{\cP}_\alpha(\rho\Vert\sigma_1,\ldots,\sigma_k),&&0<\alpha<1,\label{eq:circle-direct-dpi}\\
 \wt D^{\cP}_\alpha(\Phi(\rho)\Vert\Phi(\sigma_1),\ldots,\Phi(\sigma_k))
 &\le\wt D^{\cP}_\alpha(\rho\Vert\sigma_1,\ldots,\sigma_k),&&\alpha>1.\label{eq:circle-sand-dpi}
\end{align}
Both are nonnegative on states, and vanish when every input is the same state. The same prescription, including arc lengths and order, is used before and after the channel. To state additivity explicitly, let $\cA=(\sigma_1,\ldots,\sigma_k)$ and $\cA'=(\tau_1,\ldots,\tau_k)$, and define $\cA\otimes\cA'=(\sigma_1\otimes\tau_1,\ldots,\sigma_k\otimes\tau_k)$. Then
\begin{align}
 D_\alpha^{\cP}(\rho\otimes\omega\Vert\cA\otimes\cA')
 &=D_\alpha^{\cP}(\rho\Vert\cA)+D_\alpha^{\cP}(\omega\Vert\cA'),&&0<\alpha<1,\label{eq:multivariate-additivity}\\
 \wt D_\alpha^{\cP}(\rho\otimes\omega\Vert\cA\otimes\cA')
 &=\wt D_\alpha^{\cP}(\rho\Vert\cA)+\wt D_\alpha^{\cP}(\omega\Vert\cA'),&&\alpha>1.
\end{align}
\end{proposition}
\begin{proof}
Tensor products of labeled tuples are taken componentwise, with the same label at each boundary point. Tensoring row factors gives $H_{\cP}(\sigma_i\otimes\tau_i)=H_{\cP}(\sigma_i)\otimes H_{\cP}(\tau_i)$. Thus both overlaps are multiplicative, and their logarithms are additive.

For the direct family use the lifted labels $\rho^{\mathsf T}\otimes I$ on identity arcs and $I\otimes\sigma_i$ on the other arcs. The row center is $(\rho^{\mathsf T})^\alpha\otimes H_{\cP}$, whose quadratic form at $\Omega$ is $Q^{\cP}_\alpha$. The row minimum shows joint concavity in the original inputs. The overlap is unitarily invariant and unchanged by appending a common ancillary state $\tau$, since its factor is $\Tr\tau^\alpha\tau^{1-\alpha}=1$. Twirling a subsystem and using concavity therefore shows that partial trace increases the overlap. A unitary dilation proves the channel inequality. Pure ancillas are obtained by faithful approximation. Faithful tuples have output support $\supp\Phi(I)$, so continuity applies on this common support. Division by $\alpha-1<0$ gives DPI. Equivalently, one can apply the trace-law theorem \cite[Theorem 3.10]{CircleMeans2026}.

For the sandwiched family apply the trace-nonincreasing monotonicity in Lemma~\ref{lem:strong-monotone}. Every circle center satisfies its four hypotheses by factorization and the row minimum. The weighted-norm interpolation provides another proof \cite[Appendix B.1]{CircleMeans2026}. Finally a channel to scalars gives nonnegativity. If all inputs equal $\tau$, the center is $\tau^{1-\alpha}$ in the direct family or $\tau^{1-1/\alpha}$ in the sandwiched family, and each overlap equals one.
\end{proof}

The identity boundary label remains the identity of the output space when evaluating the relative entropy after $\Phi$. The channel need not be unital. For singular alternatives the convention is to replace each $\sigma_i$ by $\sigma_i+\varepsilon I$ and take $\varepsilon\downarrow0$, keeping $\rho\ge0$ fixed. The centers decrease to a positive semidefinite matrix, so the direct overlaps have a limit. The sandwiched overlaps increase to a limit in $[0,+\infty]$, using their equivalent expression $\Tr(\sqrt\rho H_{\cP}^{-1}\sqrt\rho)^\alpha$ before taking the limit. These extensions inherit DPI by approximation. At order zero the corresponding power $\rho^0$ is the projection onto $\supp\rho$. Appendix~\ref{app:singular} states the boundary conventions for the operational formulas.

\subsection{Paths and computation of a prescribed center}\label{sec:paths}

A vertex consists of a prescription $\cP$ and its order $\alpha$, giving the center $H_{\cP}$. Paths in $\Gamma$ join finitely many such vertices using \eqref{eq:intro-edge}, with the endpoints specified in the introduction. An edge point need not be a finite-circle center. It is a limit of such centers with the interpolated masses by the matrix-mean representation theorem \cite[Theorem 4.16]{CircleMeans2026}. Indeed the geometric mean of two center functions respects order, unitary conjugation, direct sums and tensor products, and its scalar mass vector is the convex combination of their mass vectors. We include these limiting prescriptions in the notation $D^{\cP}_\alpha$ when evaluating a path.

Each fixed point on an edge therefore inherits the relative entropy laws. Optimization over an entire path need not preserve additivity.

The direct formulas use the weighted scores $(1-\alpha)D_\alpha^{\cP}$. On faithful inputs these are evaluated continuously as $-\log\Tr\rho^\alpha H_{\cP}$, including the endpoints. At $\alpha=0$ this gives $D_0^{\cP}=-\log\Tr H_{\cP}$. At $\alpha=1$ the center is $I$ and the weighted score is zero. This supplies the values needed in the exponent formulas without selecting a common order-one continuation of the two relative entropy families.

A prescribed center can be computed from Fourier coefficients of the inverse boundary weight. For $j\in\mathbb Z$ and integers $m\ge0$, set
\begin{equation}
 C_j=\int_\T\xi^{-j}W_{\cP}(\xi)^{-1}\,\dd m(\xi),\qquad
 T_m=[C_{a-b}]_{a,b=0}^m,\qquad K_m=[(T_m^{-1})_{00}]^{-1}.\label{eq:toeplitz}
\end{equation}
Here $C_j$ is a $d\times d$ Fourier coefficient, $T_m$ is a positive definite $(m+1)d\times(m+1)d$ block matrix, and $(T_m^{-1})_{00}$ denotes the first diagonal block of its inverse. Each coefficient is an elementary integral over the constant arcs. Restricting the column minimum for $W^{-1}$ to polynomials of degree at most $m$ and eliminating their nonconstant coefficients gives the Schur complement $K_m$. Polynomial approximation gives the following limits, with $\alpha>1$ in the second expression,
\begin{equation}
 K_m\downarrow H_{\cP}^{-1},\qquad
 \wt D^{\cP}_\alpha(\rho\Vert\cA)=\lim_{m\to\infty}\frac1{\alpha-1}\log\Tr(\sqrt\rho K_m\sqrt\rho)^\alpha.\label{eq:toeplitz-limit}
\end{equation}
The matrix limit implies convergence of the trace power. Applying the polynomial column minimum to the reflected weight $W_{\cP}(\overline\xi)$ gives upper bounds on $H_{\cP}$, whose inverses give lower bounds on $H_{\cP}^{-1}$. These bounds allow both relative entropy families to be approximated from both sides. Appendix~\ref{app:computation} gives the finite minimization explicitly.

\section{Prior work and known special cases}\label{sec:cases}

We first recover the binary formulas, then evaluate the exponents for classical, commuting and pure-state hypotheses. These cases show how the circle and path optimizations simplify under additional structure. We then compare the general formulas with earlier work on geometric means and composite testing.

\subsection{Binary quantum hypothesis testing}

For one null state $\rho$ and one alternative state $\sigma$, the Chernoff exponent was established through the achievability bound of Audenaert \emph{et al.}\ and the converse bound of Nussbaum and Szko{\l}a \cite{AudenaertEtAl2007,NussbaumSzkola2009}. The direct Hoeffding exponent was obtained by Hayashi and Nagaoka \cite{Hayashi2007,Nagaoka2006}. Audenaert, Nussbaum, Szko{\l}a and Verstraete give a unified treatment, including states with different supports \cite{AudenaertEtAl2008}. In the strong converse regime, Mosonyi and Ogawa identify the exponent in terms of the sandwiched R\'enyi relative entropy \cite{MosonyiOgawa2015}. This relative entropy was introduced independently in \cite{MullerLennertEtAl2013,WildeWinterYang2014}, and its data processing properties were established in \cite{FrankLieb2013,Beigi2013}.

For the direct family, a partition with labels $I,\sigma$ and order $\alpha$ has center $H=\sigma^{1-\alpha}$. Powers of the same matrix commute, so each edge satisfies
\begin{equation}
 \sigma^{1-\alpha_0}\#_t\sigma^{1-\alpha_1}=\sigma^{1-[(1-t)\alpha_0+t\alpha_1]}.
\end{equation}
For the sandwiched family the center is $H=\sigma^{1-1/\alpha}$. Thus the prescription optimization disappears in both families, and every direct path crosses all orders in $[0,1]$. The exponents become
\begin{align}
 \dc(\rho,\{\sigma\})
 &=\max_{0\le\alpha\le1}(1-\alpha)D_\alpha(\rho\Vert\sigma),\label{eq:binary-C}\\
 \EH(\rho,\{\sigma\},r)
 &=\sup_{0<\alpha<1}\frac{1-\alpha}{\alpha}
      \big[D_\alpha(\rho\Vert\sigma)-r\big],\label{eq:binary-H}\\
 \dsc(\rho,\{\sigma\},r)
 &=\sup_{\alpha>1}\frac{\alpha-1}{\alpha}
      \big[r-\wt D_\alpha(\rho\Vert\sigma)\big].\label{eq:binary-SC}
\end{align}
The weighted quantity $(1-\alpha)D_\alpha$ at an endpoint is evaluated by the continuous overlap $-\log\Tr\rho^\alpha\sigma^{1-\alpha}$. Equations~\eqref{eq:binary-C}--\eqref{eq:binary-SC} are the quantum Chernoff, Hoeffding and Mosonyi--Ogawa strong converse formulas, respectively. They are stated here for faithful states, with $r>0$ in \eqref{eq:binary-H}. Including $\alpha=1$ in the direct supremum adds its limiting value zero. Appendix~\ref{app:singular} gives the support conventions for singular inputs, where the weak and strict direct exponents can differ at a threshold rate. They agree for faithful binary hypotheses.

\subsection{Finite classical hypotheses}

Suppose all the states are diagonal in a common basis indexed by a finite alphabet $\mathcal X$. Write their diagonal entries as $p(x)$ for the null and $q_i(x)$ for alternative $i$, and assume initially that these entries are positive. For positive probability distributions define
\begin{equation}
 D_\alpha(p\Vert q)=\frac1{\alpha-1}\log\sum_{x\in\mathcal X}p(x)^\alpha q(x)^{1-\alpha},
 \qquad \alpha>0,\quad\alpha\ne1.
\end{equation}
The Petz and sandwiched relative entropies both reduce to this expression, and the circle mean becomes the entrywise weighted geometric mean. The Chernoff and direct exponents equal the least favorable pairwise exponents \cite{MosonyiSzilagyiWeiner2022}, giving
\begin{align}
 \dc(\rho,\cA)
 &=\min_{1\le i\le k}\max_{0\le\alpha\le1}
       (1-\alpha)D_\alpha(p\Vert q_i),\label{eq:classical-C}\\
 \EH(\rho,\cA,r)
 &=\min_{1\le i\le k}\sup_{0<\alpha<1}
       \frac{1-\alpha}{\alpha}\big[D_\alpha(p\Vert q_i)-r\big].\label{eq:classical-H}
\end{align}
In \eqref{eq:classical-C}, the objective is $-\log\sum_xp(x)^\alpha q_i(x)^{1-\alpha}$, with endpoint values obtained by continuity. For \eqref{eq:classical-H}, use the same rate convention for the composite and binary problems. To prove the pairwise reduction, intersect the pairwise acceptance regions. The resulting test has type-I error bounded by the sum of the pairwise type-I errors, and its type-II error under each alternative is bounded by the corresponding pairwise error. The number of alternatives is fixed and hence does not affect an exponential rate. Restriction to one alternative gives the converse inequalities.

The order must be optimized for each alternative before taking the minimum. The following example shows that reversing these operations changes the answer. Let $p=(0.9,0.1)$ and $q=(0.5,0.5)$, take null distribution $p\otimes q$ and alternatives $q\otimes q,p\otimes p$, and put
\begin{equation}
 f(\alpha)=-\log\sum_xp(x)^\alpha q(x)^{1-\alpha}.
\end{equation}
The pairwise Chernoff curves are $f(\alpha)$ and $f(1-\alpha)$. Concavity and symmetry imply
\begin{equation}
 \max_{\alpha\in[0,1]}\min\{f(\alpha),f(1-\alpha)\}=f(1/2),
 \qquad
 \dc=\max_{\alpha\in[0,1]}f(\alpha)>f(1/2),\label{eq:classical-order-obstruction}
\end{equation}
since $f'(1/2)=\log5-\tfrac32\log3\ne0$. At a fixed order, scalar H\"older gives the minimum over geometric mixtures at an endpoint, so optimizing a center independently at each order would give precisely the smaller expression in \eqref{eq:classical-order-obstruction}. The paths in Theorem~\ref{thm:main} retain the dependence between the order and the center.

For the strong converse exponent, the alternatives enter through their weighted geometric mixtures \cite{BunthVrana2023}. Let $\lambda=(\lambda_1,\ldots,\lambda_k)$ be a probability vector and put
\begin{equation}
 q_\lambda(x)=\prod_{i=1}^kq_i(x)^{\lambda_i},\qquad
 D_\alpha(p\Vert q_\lambda)
 =\frac1{\alpha-1}\log\sum_{x\in\mathcal X}
       p(x)^\alpha\prod_{i=1}^kq_i(x)^{(1-\alpha)\lambda_i}.
\end{equation}
The geometric mixture $q_\lambda$ is generally unnormalized, and the displayed definition uses its actual entries. The exact exponent is
\begin{equation}
 \dsc(\rho,\cA,r)
 =\sup_{\alpha>1,\,\lambda}\frac{\alpha-1}{\alpha}
       \big[r-D_\alpha(p\Vert q_\lambda)\big].\label{eq:classical-SC}
\end{equation}
An equivalent expression minimizes over one probability distribution on $\mathcal X$,
\begin{equation}
 \dsc(\rho,\cA,r)
 =\min_{v\in\mathcal S(\mathcal X)}
 \left\{D(v\Vert p)+\left[r-\min_iD(v\Vert q_i)\right]_+\right\},
 \qquad [u]_+=\max\{u,0\}.\label{eq:classical-SC-types}
\end{equation}
Here $\mathcal S(\mathcal X)$ is the probability simplex and $D(v\Vert q)=\sum_xv(x)\log(v(x)/q(x))$, with $0\log0=0$. To see \eqref{eq:classical-SC-types}, average a test over coordinate permutations. It then accepts every sequence of a fixed empirical distribution with the same probability. Such a class has probability $e^{-nD(v\Vert p)+o(n)}$ under the null and $e^{-nD(v\Vert q_i)+o(n)}$ under alternative $i$. The constraints allow its acceptance probability to have exponent $[r-\min_iD(v\Vert q_i)]_+$. There are only polynomially many empirical distributions, which proves the displayed minimum. For the equivalence with \eqref{eq:classical-SC}, write $t=(\alpha-1)/\alpha$ and use
\[
 \min_v\left\{D(v\Vert p)-t\sum_i\lambda_iD(v\Vert q_i)\right\}
 =-(1-t)\log\sum_xp(x)^{1/(1-t)}
       \prod_iq_i(x)^{-t\lambda_i/(1-t)}.
\]
Taking the supremum over $0\le t<1$ and probability vectors $\lambda$, and interchanging it with the minimum over $v$ by convex minimax, gives \eqref{eq:classical-SC-types}. The endpoint $t=1$ is obtained by a limit. Neither classical formula involves circle prescriptions. Zero entries are treated by the ordered support limits in Appendix~\ref{app:singular}.

\subsection{Commuting alternatives}

Suppose the alternatives commute with one another, while the null may be arbitrary. The direct and Chernoff exponents are
\begin{align}
 \dc(\rho,\cA)&=\min_i\max_{0\le\alpha\le1}
        (1-\alpha)D_\alpha(\rho\Vert\sigma_i),\label{eq:commuting-C}\\
 \EH(\rho,\cA,r)&=\min_i\sup_{0<\alpha<1}
        \frac{1-\alpha}{\alpha}\big[D_\alpha(\rho\Vert\sigma_i)-r\big].\label{eq:commuting-H}
\end{align}
For the strong converse exponent, define
\begin{equation}
 \sigma_\lambda=\exp\Big(\sum_{i=1}^k\lambda_i\log\sigma_i\Big),\qquad
 \lambda_i\ge0,\quad\sum_i\lambda_i=1.
\end{equation}
The exponent is
\begin{equation}
 \dsc(\rho,\cA,r)
 =\sup_{\alpha>1,\,\lambda}\frac{\alpha-1}{\alpha}
       \big[r-\wt D_\alpha(\rho\Vert\sigma_\lambda)\big].\label{eq:commuting-SC}
\end{equation}
The geometric mixture is unnormalized. Optimizing over it can improve the exponent beyond choosing an individual alternative, as already occurs classically.

We prove the direct reduction using the binary quadratic comparison below.

For positive operators $A,B$, define the quadratic minimum
\begin{equation}
 Q(A,B)=\min_X\big\{\nn{(I-X)\sqrt A}_2^2+\nn{\sqrt B X}_2^2\big\}.\label{eq:quadratic-def}
\end{equation}
The harmonic comparison of Cheng and Liu \cite[Theorem~4.2]{ChengLiu2026} bounds the optimal binary testing error between $Q(A,B)$ and $2Q(A,B)$. Suppose $B_1,\ldots,B_k$ commute, and use their common eigenbasis together with an eigenbasis of $A$. The expression for $Q$ is then a sum of scalar terms $ab/(a+b)$ weighted by squared overlaps between the two bases. For nonnegative scalars $a,b_1,\ldots,b_k$,
\begin{equation}
 \max_i\frac{ab_i}{a+b_i}
 \le\frac{a\sum_i b_i}{a+\sum_i b_i}
 \le\sum_i\frac{ab_i}{a+b_i}.
\end{equation}
Apply the left inequality separately for each $i$, and sum the scalar bounds in the two eigenbases. This gives
\begin{equation}
 \max_iQ(A,B_i)\le Q\Big(A,\sum_iB_i\Big)\le\sum_iQ(A,B_i).\label{eq:commuting-harmonic}
\end{equation}
Apply this to $A=e^{nx}\rho^{\otimes n}$ and $B_i=e^{ny}\sigma_i^{\otimes n}$. The optimum with $\max_i\Tr B_iT$ and the optimum with $\Tr(\sum_iB_i)T$ differ by at most a factor $k$. Equation~\eqref{eq:commuting-harmonic} consequently identifies the weighted Bayes exponent with the minimum of the binary weighted exponents. Its zero level gives \eqref{eq:commuting-H}, and taking $x=y=0$ gives \eqref{eq:commuting-C}. The argument uses only commutativity among the alternatives.

\subsection{Other reductions for finite hypotheses}

A different pairwise reduction is proved in \cite[Corollary~IV.14]{MosonyiSzilagyiWeiner2022}. For finite null and alternative lists, assume that every null state commutes with every alternative state. The null states need not commute among themselves, and the same is true of the alternative states. Under this condition the direct and Chernoff exponents have the explicit solutions
\begin{align}
 \dc(\{\rho_j\}_j,\{\sigma_i\}_i)
 &=\min_{j,i}\max_{0\le\alpha\le1}
       (1-\alpha)D_\alpha(\rho_j\Vert\sigma_i),\label{eq:cross-commuting-C}\\
 \EH(\{\rho_j\}_j,\{\sigma_i\}_i,r)
 &=\min_{j,i}\sup_{0<\alpha<1}
       \frac{1-\alpha}{\alpha}\big[D_\alpha(\rho_j\Vert\sigma_i)-r\big].\label{eq:cross-commuting-H}
\end{align}
These formulas use faithful states, for which the weak and strict direct conventions agree. They are included in the two-list extension of Section~\ref{sec:extensions}. Here commutation is assumed between the hypotheses, whereas \eqref{eq:commuting-harmonic} assumes commutation within the alternative family.

For a pure null state $\rho=|\psi\rangle\langle\psi|$ and arbitrary alternatives, the Chernoff exponent is
\begin{equation}
 \dc(\rho,\cA)=-\log\max_i\langle\psi|\sigma_i|\psi\rangle.\label{eq:pure-null-C}
\end{equation}
Indeed $T_n=\rho^{\otimes n}$ has zero type-I error and type-II error equal to the $n$th power of the displayed maximum. For each alternative, the binary Chernoff overlap is minimized at order zero on the support of $\rho$, giving exactly the converse to \eqref{eq:pure-null-C}. The projection test also gives an infinite weak direct exponent up to and including this Chernoff rate, and an infinite strict direct exponent below it. The direct exponent above the threshold requires further analysis when the alternatives are mixed.

For finite pure hypotheses, Mosonyi, Szil\'agyi and Weiner prove the full pairwise rule for the direct and Chernoff exponents \cite[Theorem~IV.15]{MosonyiSzilagyiWeiner2022}. Write $\rho_j=|\psi_j\rangle\langle\psi_j|$, $\sigma_i=|\phi_i\rangle\langle\phi_i|$ and
\begin{equation}
 c=-\log\max_{j,i}|\langle\psi_j|\phi_i\rangle|^2.
\end{equation}
For $0\le c<\infty$, the Chernoff exponent and weak direct tradeoff are
\begin{align}
 \dc(\{\rho_j\}_j,\{\sigma_i\}_i)&=c,\label{eq:pure-lists-C}\\
 \EH(\{\rho_j\}_j,\{\sigma_i\}_i,r)
 &=\begin{cases}+\infty,&0<r\le c,\\ c,&r>c.\end{cases}\label{eq:pure-lists-H}
\end{align}
The strict direct exponent equals $+\infty$ for $0<r<c$ and equals $c$ for $r\ge c$. If $c=+\infty$, the two hypotheses have orthogonal spans and both exponents are infinite at every finite rate. The threshold distinction follows already for a pure pair, since $\Tr\rho_j^\alpha\sigma_i^{1-\alpha}=|\langle\psi_j|\phi_i\rangle|^2$ for every $0<\alpha<1$. A projection onto the span of the null tensor powers has zero type-I error and type-II exponent at least $c$, which supplies the endpoint in the weak convention.

In the strong converse regime, the same pure-state hypotheses give
\begin{equation}
 \dsc(\{\rho_j\}_j,\{\sigma_i\}_i,r)
 =\begin{cases}
 r,&\text{some null state equals an alternative state},\\
 0,&\text{the two lists have no state in common}.
 \end{cases}\label{eq:pure-lists-SC}
\end{equation}
For disjoint finite lists, the tensor powers of distinct pure states become asymptotically orthogonal. Projection onto the orthogonal complement of the alternative span consequently has zero type-II error and success tending to one for every null. If the lists share a state, that state's success is at most $e^{-nr}$, while $T_n=e^{-nr}I$ attains this bound.

Frenkel, Mosonyi, Vrana and Weiner establish a further reduction when the supports within each finite hypothesis have pairwise zero intersection \cite[Appendix~E, Corollary~E.16]{FrenkelEtAl2026}. The direct exponent is then the minimum of the pairwise direct exponents. These supports need not be orthogonal. Their result is stated using a strict rate convention, and the same convention must be used when comparing the boundary values of the exponents.

In the strong converse regime, a finite composite null against a single alternative has a simple reduction without a commutation assumption. If the null states are $\rho_1,\ldots,\rho_m$ and the acceptance probability is their minimum, then
\begin{equation}
 \dsc(\{\rho_1,\ldots,\rho_m\},\{\sigma\},r)
 =\max_j\sup_{\alpha>1}\frac{\alpha-1}{\alpha}
       \big[r-\wt D_\alpha(\rho_j\Vert\sigma)\big].\label{eq:composite-null-SC}
\end{equation}
Bunth and Vrana obtain this identity by their spectrum of multiple-state boxes \cite{BunthVrana2021}. It also follows by averaging the $m$ individual tests. The average remains feasible for the alternative constraint and achieves, for every null, at least $1/m$ times the smallest individual success probability. Restricting to each null gives the reverse inequality. The same averaging argument applies to a finite alternative list once the individual simple-null exponents are known.

\subsection{Geometric means, spectral methods and correlated hypotheses}

Multivariate quantum divergences have also been studied independently of the present testing formulas. Furuya, Lashkari and Ouseph construct multi-state quantum $f$-divergences using operator means and interpolation, and prove data processing \cite{FuruyaLashkariOuseph2023}. Their binary special cases include Petz and $(\alpha,z)$ divergences. The relative entropy families used here are built from the scalar trace laws and circle representation of \cite{CircleMeans2026}.

The pairwise rules above fail in general. Mosonyi, Szil\'agyi and Weiner construct noncommuting examples with a single null and two alternatives for which each of the relevant pairwise comparisons is strict \cite{MosonyiSzilagyiWeiner2022}. Thus the additional center variables in Theorem~\ref{thm:main} are needed already for two alternatives.

Bunth and Vrana formulate relative submajorization for continuous families of positive operators and characterize its asymptotic relaxation by the associated test spectrum \cite[Corollary~2.8 and Section~3]{BunthVrana2023}. Their Theorem~3.15 supplies a family of spectral points by evaluating sandwiched R\'enyi divergences against suitable operator geometric means. For general noncommuting alternatives the classification is left implicit. The strong converse proof below identifies the spectral points for a single null by their values on purifications. The representation theorem for matrix means then gives their circle representation \cite[Theorem~4.16]{CircleMeans2026}.

Frenkel, Mosonyi, Vrana and Weiner develop single-copy bounds by replacing each hypothesis with suitable unnormalized positive operators satisfying tensor domination \cite{FrenkelEtAl2026}. Their characterization shows that for two inputs the weighted Kubo--Ando means are optimal within that comparison framework. For one null and two alternatives their bounds include
\begin{align}
 \EH(\rho,\{\sigma_1,\sigma_2\},r)
 &\le\inf_{t\in[0,1]}E_{\mathrm H}(\rho,\{\sigma_1\#_t\sigma_2\},r),\label{eq:literature-H-mean}\\
 \dsc(\rho,\{\sigma_1,\sigma_2\},r)
 &\ge\sup_{t\in[0,1]}E_{\mathrm{sc}}(\rho,\{\sigma_1\#_t\sigma_2\},r),\label{eq:literature-SC-mean}
\end{align}
with the direct convention aligned on both sides. The binary exponents on the right are evaluated on positive operators, since a geometric mean of states need not have trace one. These inequalities are recovered by restricting our centers to the prescriptions derived from a fixed geometric mean. The strict examples in Appendix~\ref{app:separation} show that this restriction can lose information in each regime. The broader circle constructions and their relation to multivariate relative entropies also fit the program of geometric relative entropies and barycentric R\'enyi divergences developed in \cite{MosonyiBunthVrana2024}.

Regularized formulas arise in several related composite problems. Berta, Brand\~ao and Hirche characterize a composite Stein problem for convex combinations of frozen i.i.d. states by a regularized relative entropy \cite{BertaBrandaoHirche2021}. Fang and Hayashi establish regularized Hoeffding expressions for convex, compact sequences of hypotheses that are stable under tensor products, and obtain strong converse formulas under additional assumptions \cite[Theorems~27 and~32]{FangHayashi2026}. The frozen finite family in \eqref{eq:errors} generally lacks this stability, since
\begin{equation}
 \conv\{\sigma_i^{\otimes n}\}_i\otimes\conv\{\sigma_i^{\otimes m}\}_i
 \nsubseteq\conv\{\sigma_i^{\otimes(n+m)}\}_i
\end{equation}
in general. Convexification at each block length preserves the testing errors, while taking the tensor-stable closure changes the operational family.

Cheng and Liu also use the binary harmonic comparison in multiple-state discrimination \cite{ChengLiu2026}, where the measurement has one outcome for each state. We apply that comparison to the sums of operators representing the two hypotheses. All alternatives then share a common rejecting outcome, as required by \eqref{eq:errors}.

\section{Converse bounds}\label{sec:converse}

We first treat two finite lists of positive operators $(A_i)_{i\in L}$ and $(B_j)_{j\in R}$, where $L$ and $R$ are disjoint nonempty index sets. Their sums on $n$ copies define the binary testing problem
\[
 A^{(n)}=\sum_{i\in L} A_i^{\otimes n},\qquad B^{(n)}=\sum_{j\in R}B_j^{\otimes n},
 \qquad e_n=\min_{0\le T\le I}\Tr\big[A^{(n)}(I-T)+B^{(n)}T\big].
\]
We also need the weighted version of the single-null problem. For real $x,r$ define the tilted testing exponent
\begin{equation}
 \cB(x,r)=\lim_{n\to\infty}-\frac1n\log\min_{0\le T_n\le I}
 \{e^{nx}a_n(T_n)+e^{nr}b_n(T_n)\}.\label{eq:weighted-bayes}
\end{equation}
It is obtained from the preceding sum-risk problem by taking $A_0=e^x\rho$ and $B_j=e^r\sigma_j$. Replacing the maximum over alternatives by their sum changes the optimum by a factor between one and $k$, which leaves its exponential rate unchanged. The proof below establishes the existence of the limit in \eqref{eq:weighted-bayes}. Different rates can be absorbed into the alternatives in the same way.

\subsection{A one-shot quadratic comparison}\label{sec:quadratic}
\begin{lemma}\label{lem:quadratic} For positive semidefinite $A,B$ of the same size, let $Q(A,B)$ be the quadratic minimum in \eqref{eq:quadratic-def}. Then $Q(A,B)\le\min_{0\le T\le I}\Tr[A(I-T)+BT]\le2Q(A,B)$.\end{lemma}\begin{proof} In \eqref{eq:quadratic-def}, the matrix $X$ is unrestricted and $\nn{\cdot}_2$ is the Hilbert--Schmidt norm. In the eigenbases $(a_i,u_i)$ of $A$ and $(b_j,v_j)$ of $B$, each entry $z=\langle v_j,Xu_i\rangle$ separately minimizes
\[
 a_i\abs{\langle v_j,u_i\rangle-z}^2+b_j\abs z^2.
\]
It follows that $Q=\sum_{ij}a_i b_j(a_i+b_j)^{-1}|\langle v_j,u_i\rangle|^2$, with $0/0=0$. For the lower bound, take $X$ to be an optimal projection test for $A$ against $B$. Such a test is the spectral projection onto the positive eigenvalues of $A-B$, with any choice on the zero eigenspace. The upper bound follows from the positive-operator comparison of Cheng and Liu \cite[Theorem 4.2 at parameter $1/2$]{ChengLiu2026}. A common rescaling multiplies both quantities by the same scalar.

\end{proof}
For the block-length-$n$ inputs, the lemma gives
\begin{equation}
 Q(A^{(n)},B^{(n)})\le e_n\le 2Q(A^{(n)},B^{(n)}).\label{eq:direct-5}
\end{equation}
\subsection{A variational polynomial representation}
Use column vectorization in $V=\C^d\otimes\C^d$. Write $\Omega=\vecop(I)$ and $\ell(z)=\Omega^\dagger z$. Define one matrix per label,
\[
 M_i=A_i^{\mathsf T}\otimes I\quad(i\in L),\qquad
 M_j=I\otimes B_j\quad(j\in R).
\]
Regroup tensor factors copy by copy and write $v=\vecop(X)\in V^{\otimes n}$. The quadratic objective for $Q(A^{(n)},B^{(n)})$ becomes
\begin{equation}
 \sum_{i\in L}\nn{(M_i^{1/2})^{\otimes n}(\Omega^{\otimes n}-v)}^2+
 \sum_{j\in R}\nn{(M_j^{1/2})^{\otimes n}v}^2.\label{eq:direct-6}
\end{equation}
All coefficient operators commute with permutations of the $n$ pairs. Orthogonal projection onto $\operatorname{Sym}^n V$ fixes $\Omega^{\otimes n}$ and can only decrease this objective.

For a positive semidefinite matrix $M$ write $E(M)=M^{1/2}\overline{\mathbb B}$, where $\overline{\mathbb B}$ is the closed Euclidean unit ball of $V$. Put $E_i=E(M_i)$ and
\[
 K_L=\bigcup_{i\in L} E_i,\quad K_R=\bigcup_{j\in R} E_j,\quad K=K_L\cup K_R .
\]
Let $\nn{\cdot}_S$ denote the supremum norm on $S$. Define
\[
 \delta_n=\inf_{p\ \mathrm{homogeneous\ of\ degree}\ n}
 \max\{\nn{p-\ell^n}_{K_L},\nn p_{K_R}\},
\]
using holomorphic polynomials. Set $D=\dim_\C V=d^2$ and $N_n=\binom{n+D-1}{D-1}$. The testing error and the polynomial approximation error satisfy
\begin{equation}
 \delta_n^2\ \le\ e_n\ \le\ 2(|L|+|R|)N_n\,\delta_n^2 .\label{eq:direct-7}
\end{equation}
Indeed, every such polynomial has the form $p(z)=v^\dagger z^{\otimes n}$ for a symmetric tensor $v$. Its supremum on $E_i$ lies between $\nn{(M_i^{1/2})^{\otimes n}v}/\sqrt{N_n}$ and $\nn{(M_i^{1/2})^{\otimes n}v}$. The upper bound is Cauchy--Schwarz. For the lower bound average the squared modulus on $M_i^{1/2}z$ with $z$ uniform on the unit sphere. The average of $(zz^\dagger)^{\otimes n}$ is the symmetric projector divided by $N_n$, by unitary invariance and trace one. Apply the same argument to $\ell^n-p$ and use \eqref{eq:direct-5}--\eqref{eq:direct-6}.

\subsection{The geometric quantity controlling the exponent}
The polynomial hull of $K$ is the compact set
\[
 \widehat K=\{z:|p(z)|\le\nn p_K\text{ for every holomorphic polynomial }p\}.
\]
For positive definite labels define $h_*$ as the supremum of the real $h\ge0$ for which a rectifiable path in
\[
 \widehat K\cap\{z:\ell(z)=h\}
\]
joins a point of $K_L$ to a point of $K_R$. Such a path may be constant. The number $h_*$ is finite and positive because $K$ is bounded and every ellipsoid contains a ball about zero.

The role of the slice is that $\ell^n$ is constant there. A polynomial approximating $\ell^n$ on the left and zero on the right must change by almost $h^n$ along a connecting path. Its tangential derivatives, however, are controlled by the approximation error on the original ellipsoids. Polynomial convexity carries this control to the entire hull. If there is no such connection at a larger height, holomorphic extension separates the two target values. These two observations produce the matching bounds below.

\begin{theorem}\label{thm:polynomial-limit} For positive definite labels,
\begin{equation}
 \lim_{n\to\infty}\delta_n^{1/n}=h_*,\qquad
 \lim_{n\to\infty}-n^{-1}\log e_n=-2\log h_* .\label{eq:direct-8}
\end{equation}
\end{theorem} The second assertion follows from the first and \eqref{eq:direct-7}. The converse and achievability arguments below prove the first.

\subsection{A path converse}\begin{lemma}\label{lem:path-converse} With $h_*$ defined above, $\liminf_n\delta_n^{1/n}\ge h_*$.\end{lemma}\begin{proof}
Choose $c>0$ with $c\overline{\mathbb B}\subseteq E_i$ for all $i$. Fix a degree $n\ge1$ homogeneous polynomial $p$ with approximation error $\delta$. For a unit vector $v\in\ker\ell$, the holomorphic directional derivative satisfies
\[
 \partial_v(p-\ell^n)=\partial_v p .
\]
This eliminates the difference between the two approximation targets.

For $z\in E_i$ and $|\zeta|\le c/n$, convexity gives $z+\zeta v\in(1+1/n)E_i$. On this larger ellipsoid the relevant error polynomial has norm at most $(1+1/n)^n\delta$ by homogeneity. The Cauchy estimate in $\zeta$ at zero yields
\[
 |\partial_v p(z)|\le \frac{\mathrm e n}{c}\delta.
\]
Since $\partial_v p$ is a polynomial, the same inequality holds throughout $\widehat K$.

A path in the slice $\ell=h$ of length $L_0$ has tangent in $\ker\ell$ almost everywhere in an arc-length parametrization. The two endpoint values of $p$ differ by at least $h^n-2\delta$. Integrating the derivative therefore gives
\[
 h^n\le\left(2+\frac{\mathrm e n L_0}{c}\right)\delta .
\]
Taking the infimum over $p$, then the lower limit of $n$th roots, and finally the supremum over fixed paths gives
\begin{equation}
 \liminf_n\delta_n^{1/n}\ge h_* .\label{eq:direct-9}
\end{equation}

\end{proof}\subsection{A useful property of the hull}
For $0<\lambda<1$ and $u\in c\overline{\mathbb B}$, the affine map
\[
 z\longmapsto\lambda z+(1-\lambda)u
\]
preserves each $E_i$ by convexity. Hence it preserves $\widehat K$ by composition with polynomials. In particular $\lambda\widehat K\subset\operatorname{int}\widehat K$. This gives room to pass from the closed hull to an open neighborhood while changing the height by arbitrarily little.

We also use that each $E_i$ is balanced, i.e. $wE_i\subseteq E_i$ for every complex $w$ with $|w|\le1$. This permits uniform Cauchy estimates on complex lines through zero.

\subsection{A one-shot strong converse bound}
The sandwiched relative entropies give a bound for every test through the following weighted-norm contraction.
\begin{lemma}\label{lem:strong-monotone}
Write $B=(B_1,\ldots,B_k)$ and $B'=(B_1',\ldots,B_k')$. Let $H$ preserve order and respect simultaneous unitary conjugation, direct sums and tensor products, with scalar restriction $H(b)=\prod_i b_i^{w_i}$ and $\sum_iw_i=1-1/p$, $1\le p\le\infty$. Put $h_H(A;B)=\|H(B)^{-1/2}AH(B)^{-1/2}\|_p$. If $\Phi$ is completely positive and trace-nonincreasing, $A'\le\Phi(A)$ and $\Phi(B_i)\le B_i'$, then $h_H(A';B')\le h_H(A;B)$. The references are positive definite and the signals may be semidefinite.
\end{lemma}
\begin{proof}
First, if $V$ is a contraction and $VB_jV^\dagger\le B'_j$ for every $j$, then
\begin{equation}\label{eq:strong-contraction-mean}
 VH(B)V^\dagger\le H(B').
\end{equation}
Complete the coisometry $[V,\sqrt{I-VV^\dagger}]$ to a unitary. Conjugate the padded references $B_j\oplus\varepsilon I$. Their first diagonal block is at most $B'_j+\varepsilon I$. A simultaneous Schur majorant is $(B'_j+2\varepsilon I)\oplus MI$ for sufficiently large $M$, since the set of references is finite. Apply order, unitary equivariance and direct sums, then compress and drop the positive padded contribution. Letting $\varepsilon\downarrow0$ gives \eqref{eq:strong-contraction-mean}. The limit follows by trapping the perturbed references between $B'$ and $(1+c\varepsilon)B'$ and using scalar homogeneity.

The matrix $H(B')^{-1/2}VH(B)^{1/2}$ is consequently a contraction. The ideal property of Schatten norms gives
\[
 h_H(VAV^\dagger;B')\le h_H(A;B).
\]
For a completely positive trace-nonincreasing map of Kraus rank $N$, each Kraus operator is a contraction and satisfies the same reference bounds. The triangle inequality and monotonicity in the positive signal therefore give
\[
 A'\le\Phi(A),\quad\Phi(B_j)\le B'_j\quad\Longrightarrow\quad
 h_H(A';B')\le N h_H(A;B).
\]

To remove this factor, use the common Schur--Weyl decomposition $Z^{\otimes n}=\bigoplus_\lambda Z_\lambda\otimes I_{m_\lambda}$ and compress it to $\widehat Z_n=\bigoplus_\lambda m_\lambda Z_\lambda$. Its dimension $D_n$ is polynomial in $n$, as proved in Appendix~\ref{app:compression}. The sum and scalar laws show $h_H(\widehat A_n;\widehat B_n)=h_H(A;B)^n$. Compress the input and output in this way. The recovery channel appends $I_{m_\lambda}/m_\lambda$ in each block. The compression channel removes entries between distinct blocks and traces out the multiplicity factors. They take each compressed tensor-power input exactly back to its original power, and each original output power to its compressed version. Composing with $\Phi^{\otimes n}$ gives a completely positive trace-nonincreasing map of Choi rank at most $D_nD'_n$. Hence
\[
 h_H(A';B')^n\le D_nD'_n h_H(A;B)^n.
\]
Taking $n$th roots proves the stated contraction.

\end{proof}
\begin{proposition}\label{prop:sc-converse}
The strong converse exponent is bounded below by the right side of \eqref{eq:main-SC}.
\end{proposition}
\begin{proof}
Fix a circle mean $H$ with alternative masses $w_i$ and identity mass $1/p$. Apply Lemma~\ref{lem:strong-monotone} to the scalar-valued test map $X\mapsto\Tr T_nX$. If its success on $\rho^{\otimes n}$ is $s_n$ and its type-II probabilities are at most $e^{-nr_i}$, the scalar restriction gives
\[
 s_n e^{n\sum_iw_i r_i}\le h_H(\rho;\cA)^n.
\]
Take logarithms, divide by $n$ and optimize over circle centers. For common $r_i=r$ and $p=\alpha>1$ this is the desired bound.
\end{proof}

\section{Achievability}\label{sec:achieve}
\subsection{Holomorphic separation}
We complete the polynomial characterization by constructing approximants with the exponent determined by $h_*$.
\begin{lemma}\label{lem:holomorphic-upper} For the faithful-input polynomial problem, $\limsup_n\delta_n^{1/n}\le h_*$.\end{lemma}\begin{proof}
Fix $h>h_*$ and choose $\lambda>1$ so close to one that $h/\lambda>h_*$. The interior contraction property of $\widehat K$ gives an open Stein neighborhood $U$ with
\[
 \widehat K\subset U\subset\operatorname{int}(\lambda\widehat K).
\]
Indeed a polynomially convex compact set has a basis of such neighborhoods. Inside a large open polydisc, finitely many inequalities $|p_j|<1$ suffice to include the hull and exclude the compact part outside the desired open set, by polynomial separation. This open polyhedron is Stein, for instance by embedding it as the closed graph of the $p_j$ in a product of the polydisc with unit discs.

Let $Z=U\cap\{\ell=h\}$. No connected component of $Z$ meets both $K_L$ and $K_R$. Otherwise two such points can be joined by a polygonal path in that component, which is open in the hyperplane. Scaling by $1/\lambda$ would produce a forbidden path at height $h/\lambda$, with its endpoints still in the corresponding ellipsoids.

On $Z$ take the locally constant function equal to one on the components meeting $K_L$ and zero on every other component. The Cartan extension theorem \cite{Forstneric2017} gives a holomorphic extension $g$ on $U$, since $Z$ is a closed complex submanifold of $U$. If $Z$ is empty use $g=0$.

\subsubsection{Extracting homogeneous polynomials}
The quotients
\[
 f_L=\frac{g-1}{1-\ell/h},\qquad f_R=\frac{g}{1-\ell/h}
\]
extend holomorphically to neighborhoods of $K_L$ and $K_R$ respectively. At any point of the relevant set on $Z$ the numerator vanishes on a neighborhood in the hyperplane, hence is divisible locally by its defining linear equation.

Let $p_n$ be $h^n$ times the degree-$n$ Taylor term of $f_R$ at zero. Since $f_R-f_L=(1-\ell/h)^{-1}$ as germs at zero, $p_n-\ell^n$ is $h^n$ times the degree-$n$ term of $f_L$. For every $z\in K_R$ use the Cauchy coefficient estimate for $w\mapsto f_R(wz)$ on $|w|=1$, and likewise for $K_L$. Balancedness gives
\[
 \delta_n\le h^n\max\{\nn{f_R}_{K_R},\nn{f_L}_{K_L}\}.
\]
Thus $\limsup_n\delta_n^{1/n}\le h$. Letting $h\downarrow h_*$ proves \eqref{eq:direct-8} together with \eqref{eq:direct-9}. The passage from these polynomials to the achievable error uses the upper bound in \eqref{eq:direct-7}.
\end{proof}

\subsection{The hull as a union of circle ellipsoids}
We next express the polynomial hull through circle means. For the fixed positive definite inputs $(M_i)$, let $\mathcal H$ be the closure of their row centers over finite arc partitions. By \eqref{eq:row-min}, these centers have common positive upper and lower bounds.

\begin{lemma}\label{lem:ellipsoid-hull} For $K=\bigcup_i E(M_i)$,
\begin{equation}
 \widehat K=\bigcup_{M\in\mathcal H}E(M).\label{eq:direct-10}
\end{equation}
\end{lemma} This is an ellipsoid version of the analytic-disc argument in \cite[Theorem 4.7]{CircleMeans2026}. That theorem concerns similar orbits. We give the argument for the sets needed here.

\begin{proof} First consider a center. For a boundary labeling $W$ let $G$ be its row factor, so $W=GG^\dagger$ almost everywhere on $\T$, with $G$ and $G^{-1}$ bounded analytic. Its center is $M=G(0)G(0)^\dagger$. Every $z\in E(M)$ is $G(0)v$ with $\nn v\le1$. The analytic disc $G(\cdot)v$ has boundary in $K$ almost everywhere. For every polynomial $p$, the bounded analytic function $p(G(\cdot)v)$ has modulus at zero at most $\nn p_K$. This gives the inclusion, also for limiting centers by continuity of the square root.

Conversely, for $z\in\widehat K$, the disc theorem \cite[Corollary 1.4]{DrinovecForstneric2012} gives uniformly bounded analytic discs $f_m$ continuous on the closed disc, centered at $z$, with boundary distance to $K$ tending to zero in measure. One takes a fixed bounded open neighborhood of the compact hull in $\C^D$ in that theorem.

At each boundary point choose the first label minimizing distance to its ellipsoid. Approximate this finite measurable partition by finite unions of arcs with discrepancy in measure tending to zero. Write $W_m$ for the resulting weights and $G_m$ for their row factors. The operator norms of $G_m^{-1}$ on the boundary have a common bound by uniform positive definiteness. Since $G_m(\xi)$ carries the unit ball onto the labeled ellipsoid, we get
\[
 \nn{G_m(0)^{-1} z}^2\le
 \int_{\T}\nn{G_m(\xi)^{-1}f_m(\xi)}^2\,\dd m(\xi)\le1+o(1).
\]
The first inequality is the mean-square bound for analytic functions. The second uses uniform boundedness on exceptional sets of vanishing measure. Taking a convergent subsequence of the centers gives \eqref{eq:direct-10}.
\end{proof}

\subsection{From ellipsoids to finite paths}
The height $h_*$ can now be computed along finite chains of circle means. Take row centers $N_0,\ldots,N_m$ of the lifted labels, starting at an original left label and ending at an original right label. On each edge put $N(u)=N_{j-1}\#_uN_j$. These chains satisfy
\begin{equation}
 h_*^2=\sup_{\text{chains}}\ \min_{\text{edges},\,0\le u\le1}\Omega^\dagger N(u)\Omega .\label{eq:direct-11}
\end{equation}

\begin{proof} Each intermediate ellipsoid is contained in $\widehat K$. Indeed the two-label circle center of $P,Q$ with respective masses $1-u,u$ is $P\#_u Q$ \cite[Section 3]{CircleMeans2026}. The corresponding analytic disc places the ellipsoid inside the hull of $E(P)\cup E(Q)$, itself contained in $\widehat K$. For $h^2$ no larger than the minimum on this chain, the curve
\[
 z(u)=\frac{h\,N(u)\Omega}{\Omega^\dagger N(u)\Omega}
\]
is piecewise smooth, lies in $E(N(u))$, and has $\ell(z(u))=h$. This proves one direction.

Conversely, scale a witnessing path at height $h>0$ by $\lambda<1$. By \eqref{eq:direct-10}, every point of the scaled path belongs to the interior of an actual center ellipsoid. Indeed scaling first gives strict inclusion in a limiting ellipsoid, which persists under approximation. The original endpoint labels can be used at the scaled endpoints. Compactness and subdivision of the parameter interval give a finite chain of these ellipsoids with consecutive overlaps on $\ell=\lambda h$. If $z\in E(P)\cap E(Q)$, then
\[
 z^\dagger(P\#_u Q)^{-1}z
 \le z^\dagger((1-u)P^{-1}+uQ^{-1})z\le1
\]
by the weighted arithmetic-geometric mean inequality. The maximum of $|\ell|^2$ over $E(N)$ is $\Omega^\dagger N\Omega$. The minimum in \eqref{eq:direct-11} is therefore at least $\lambda^2 h^2$. Let $\lambda\uparrow1$ and take the supremum over witnessing paths.

\end{proof}\subsection{Proof of the direct and Chernoff formulas}
With one null, the lifted labels are $(e^x\rho)^{\mathsf T}\otimes I$ and $I\otimes e^r\sigma_i$. If a prescription $\cP$ assigns mass $\alpha$ to the null label, its lifted center is
\[
 N=e^{\alpha x+(1-\alpha)r}(\rho^{\mathsf T})^\alpha\otimes H_{\cP} .
\]
This follows by tensoring row factors, using the two-label formula on the first factor and scalar multiplication of labels on the second \cite[Eq. (B.1)]{CircleMeans2026}. The identity persists along edges by tensor multiplicativity of $\#_u$. Together with \eqref{eq:vec}, equations \eqref{eq:direct-8} and \eqref{eq:direct-11} yield the weighted path formula \eqref{eq:weighted-path}.

\subsection{The weighted risk and direct error constraints}

The weighted exponent \eqref{eq:weighted-bayes} has the path representation obtained at the end of the direct proof,

\begin{equation}
 \cB(x,r)=\inf_{\gamma\in\Gamma}\max_{(\alpha,\cP)\in\gamma}
 \{(1-\alpha)D_\alpha^{\cP}(\rho\Vert\cA)-\alpha x-(1-\alpha)r\}.\label{eq:weighted-path}
\end{equation}
Taking $x=r=0$ gives the Chernoff identity. To obtain the direct exponents, we identify the weak and strict rate constraints with levels of this weighted exponent.

\begin{proposition}\label{prop:direct-completion}
For $r\ge0$, the weak direct exponent and its strict counterpart satisfy
\begin{align}
 \EH(\rho,\cA,r)&=\sup\{x\ge0:\cB(x,r)\ge0\},\label{eq:weak-level}\\
 \EH^{>}(\rho,\cA,r)&=\sup\bigl(\{0\}\cup\{x\ge0:\cB(x,r)>0\}\bigr).\label{eq:strict-level}
\end{align}
Both equalities also hold with an upper limit in the optimized type-I exponent. For $r>0$, substituting \eqref{eq:weighted-path} into \eqref{eq:weak-level} gives \eqref{eq:main-H}.
\end{proposition}
\begin{proof}
If the optimal tilted risk has nonnegative exponent, its optimizers have type-I and type-II lower rates at least $x$ and $r$, respectively. A strictly positive tilted exponent gives a positive margin in both rates. Conversely, suppose a test sequence has upper type-I rate greater than $x$ and lower type-II rate at least $r$. For every $\eta>0$ its tilted risk is at most $2e^{n\eta}$ on a subsequence. Existence of the full optimal limit forces $\cB(x,r)\ge-\eta$, hence $\cB(x,r)\ge0$. If the type-II lower rate exceeds $r$, the subsequence has a fixed positive margin in both exponents, giving $\cB(x,r)>0$. Take suprema over $x$ to obtain both level formulas. Always rejecting supplies the value zero in the strict case. Always accepting gives $\EH(\rho,\cA,0)=+\infty$ in the weak convention.

For $r>0$, paths in $\Gamma_+$ suffice in \eqref{eq:weighted-path}. Insert identity arcs of arbitrarily small total length at internal vertices with zero identity mass. Their centers converge by the continuity estimate in \cite[Eq. (3.8)]{CircleMeans2026}, and the edge scores converge uniformly. On each such path the score at the last vertex is $-r<0$. For a point $(\alpha,\cP)$ on the path, the ratio
\[
 \frac{1-\alpha}{\alpha}\big[D_\alpha^{\cP}(\rho\Vert\cA)-r\big]
\]
tends to $-\infty$ as that vertex is approached. For a fixed $x$, the maximum tilted score on the path is nonnegative exactly when its ratio supremum is at least $x$. Therefore $\cB(x,r)\ge0$ holds exactly when every path in $\Gamma_+$ has ratio supremum at least $x$. Taking the supremum of such $x$ gives \eqref{eq:main-H}. Finally $\EH^>(r)=\lim_{\eta\downarrow0}\EH(r+\eta)$ follows from the strict constraint itself.
\end{proof}

\subsection{The spectral reduction}
We use asymptotic comparison of positive-operator tuples to prove the matching strong converse bound. Write $x=(A;B_1,\ldots,B_k)$, allowing arbitrary traces, and equip these tuples with componentwise direct sums and tensor products. Write $x\succeq x'$ if a completely positive trace-nonincreasing map $\Phi$ satisfies $\Phi(A)\ge A'$ and $\Phi(B_j)\le B'_j$ for every $j$.

A real spectral point is a monotone unital multiplicative function $f$ that adds under direct sums. A tropical spectral point replaces addition by maximum and is normalized by $f(2;1,\ldots,1)=2$. Bunth and Vrana's asymptotic comparison theorem applies to this semiring, with power universal element $u=(2;1,\ldots,1)$ \cite[Corollary 2.8 and Propositions 3.2--3.3]{BunthVrana2023}. It states that
\[
 u^{\otimes l_n}\otimes x^{\otimes n}\succeq y^{\otimes n}
 \quad\text{for some }l_n=o(n)
\]
if and only if $f(x)\ge f(y)$ for every real and normalized tropical spectral point.

The scalar classification \cite[Proposition 3.5]{BunthVrana2023} gives, after taking the $p$th root in the real case,
\begin{equation}\label{eq:normalized-spectral-laws}
 h(a;b_1,\ldots,b_k)=a\prod_j b_j^{-w_j},\qquad
 w_j\ge0,\qquad \sum_jw_j=1-\frac1p,
\end{equation}
where $p\in[1,\infty]$. In the tropical case $h=f$ and $p=\infty$. The normalized function $h$ is multiplicative, monotone under the preceding preorder, and satisfies
\[
 h(x\oplus y)=\big\|(h(x),h(y))\big\|_p.
\]
In particular $h(cA;cB)=c^{1/p}h(A;B)$ and $h(cA;B)=c\,h(A;B)$.

Let $s_n$ denote the optimal success with constraints $\Tr T B_j^{\otimes n}\le e^{-nr_j}$. Product tests give $s_{m+n}\ge s_ms_n$, hence $E=\lim_n-n^{-1}\log s_n=\inf_n-n^{-1}\log s_n$. Positivity of the inputs gives a finite lower and upper exponential bound, also without trace normalization. For $y=(e^{-R};e^{-r_1},\ldots,e^{-r_k})$, maps to scalars are the effect tests. Thus asymptotic comparison with $y$ is equivalent to $R\ge E$. Applying the scalar formula yields
\begin{equation}\label{eq:strong-spectral-formula}
 E=\sup_h\left\{\sum_jw_jr_j-\log h(A;B)\right\}.
\end{equation}
The exponent is therefore determined by the normalized spectral points $h$. The next lemma identifies their matrix form.

\begin{lemma}[Normalized spectral points]\label{lem:strong-classification}
The normalized spectral points with the scalar weights in \eqref{eq:normalized-spectral-laws} are precisely
\[
 h(A;B)=\|H(B)^{-1/2}AH(B)^{-1/2}\|_p,
\]
where $H$ assigns a positive definite matrix in the same dimension to each positive definite reference tuple, in every dimension. The function $H$ preserves componentwise order and respects simultaneous unitary conjugation, direct sums and tensor products. Its scalar restriction is $H(b)=\prod_jb_j^{w_j}$.
\end{lemma}
\begin{proof}
Extend $h$ to positive semidefinite signals by $h(A;B)=\lim_{\varepsilon\downarrow0}h(A+\varepsilon I;B)$. Order and signal homogeneity give $h(0;B)=0$. The sum identity passes to this extension directly. For tensors use, when $0<\varepsilon\le1$,
\[
 A\otimes D+\varepsilon^2I\le(A+\varepsilon I)\otimes(D+\varepsilon I)
 \le A\otimes D+\varepsilon(\|A\|_\infty+\|D\|_\infty+1)I.
\]
The tensor identity follows by taking limits.

Given $X\ge0$, choose a purification $\psi_X$ and define
\[
 J_B(X)=h(\psi_X\psi_X^\dagger;B_1\otimes I,\ldots,B_k\otimes I).
\]
Unitary freedom of purification, together with zero-signal padding, makes this independent of the auxiliary space. It is positively homogeneous and multiplicative on tensor products.

To prove additivity, purify $X+Y$ as $\psi_X\otimes|0\rangle+\psi_Y\otimes|1\rangle$. On $n$ copies, pinch according to the number $l$ of zero flags. The pinching has $n+1$ blocks and preserves every reference. The pinching inequality therefore bounds the value after pinching between $J_B(X+Y)^n/(n+1)$ and $J_B(X+Y)^n$. A controlled permutation of the system--auxiliary pairs, preserving the references, makes its value equal to
\[
 \left\|\left(\binom nl J_B(X)^lJ_B(Y)^{n-l}\right)_{l=0}^n\right\|_p.
\]
Here the coherent flag-type vector has squared norm $\binom nl$. A unit pure signal against identity references evaluates to one, by diagonalization and the scalar formula. The displayed norm lies between $(J_B(X)+J_B(Y))^n/(n+1)$ and $(J_B(X)+J_B(Y))^n$. Taking $n$th roots proves $J_B(X+Y)=J_B(X)+J_B(Y)$.

Consequently $J_B(X)=\Tr K(B)X$ for a unique positive matrix $K(B)$. Comparison with scalar identity references makes $K(B)$ strictly positive. Rank-one tests give $h(vv^\dagger;B)=v^\dagger K(B)v$. They also show that $K$ is order reversing and unitarily equivariant. For direct sums, conjugation by independent block phases removes the off-diagonal blocks of $K$, and vectors supported in each summand identify the remaining blocks. For tensor products, test on positive product matrices, which span the Hermitian matrices. Thus $H=K^{-1}$ has the four stated laws and the required scalar restriction.

At fixed $B$ the unit sublevel set of $h$ in its signal is convex. Apply the forget-flag channel to $t(A;B)\oplus(1-t)(D;B)$, scaling all entries in each block. Its references become $B$, and its value is at most one if both original values are at most one. Positive homogeneity then gives subadditivity. Applying it to a rank-one decomposition of $A$ yields
\begin{equation}\label{eq:strong-rank-one-bounds}
 \|K^{1/2}AK^{1/2}\|_\infty\le h(A;B)\le\Tr KA.
\end{equation}
The lower bound follows from $A\ge A^{1/2}vv^\dagger A^{1/2}$ and maximization over unit $v$.

Both $h(A;B)$ and $\|K^{1/2}AK^{1/2}\|_p$ are within a factor $d$ of each other in dimension $d$. For every fixed local dimension, use the common Schur--Weyl decomposition detailed in Appendix~\ref{app:compression}
\[
 Z^{\otimes n}\simeq\bigoplus_\lambda Z_\lambda\otimes I_{m_\lambda},\qquad
 \widehat Z_n=\bigoplus_\lambda m_\lambda Z_\lambda.
\]
The compressed dimension $D_n=\sum_\lambda\dim Z_\lambda$ is polynomial in $n$, since it is at most $\binom{n+d^2-1}{d^2-1}$. The direct-sum and common-scaling identities imply
\[
 h(\widehat A_n;\widehat B_n)=h(A;B)^n.
\]
Indeed a multiplicity of $m$ and multiplication of every input in the block by $m$ both contribute $m^{1/p}$. The same identity holds for the proposed Schatten expression. Apply the dimension comparison in the compressed space and take $n$th roots to conclude
\[
 h(A;B)=\|H(B)^{-1/2}AH(B)^{-1/2}\|_p.
\]

Conversely, an expression built from such a function $H$ has the scalar, sum and tensor laws, and is monotone by Lemma~\ref{lem:strong-monotone}. Thus it defines a normalized spectral point.
\end{proof}

\subsection{Proof of strong converse achievability}
The matrix-mean representation theorem \cite[Theorem 4.16]{CircleMeans2026} identifies the functions with the four laws in Lemma~\ref{lem:strong-classification} as simultaneous locally uniform limits of single-circle centers. Their scalar masses are held fixed. For the restriction in \eqref{eq:normalized-spectral-laws}, the alternative masses are $w_j$ and the identity mass is $1/p$. Continuity of the Schatten norm in a positive definite center permits approximation by these circle means.

At $p=1$ the degree is zero, so comparison with scalar identities forces $H=I$. At $p=\infty$, replace a degree-one mean $H$ by $H^{1-1/q}$ and let $q\to\infty$. These means still have the four laws, by the Loewner--Heinz inequality and the tensor identity for powers. Their finite-order objectives tend to the tropical objective. Thus $1<p<\infty$ suffices for the supremum on states, with the value zero obtained in the limit $p\downarrow1$.

For $1<p<\infty$, set $\alpha=p$. Substitution in \eqref{eq:strong-spectral-formula} gives
\[
 E=\sup_{\alpha>1}\sup_{\cP}
 \left\{\sum_jw_jr_j
       -\frac{\alpha-1}{\alpha}\wt D_\alpha^{\cP}(A\Vert B_1,\ldots,B_k)\right\}.
\]
The masses $w_j$ belong to $\cP$, and the relative entropy is evaluated on the positive operators without trace normalization. Combining this spectral formula with Proposition~\ref{prop:sc-converse} proves \eqref{eq:main-SC} and completes Theorem~\ref{thm:main}.

\section{Extensions and consequences}\label{sec:extensions}

\subsection{Different constraints for the alternatives}

Suppose alternative $i$ has required type-II exponent $r_i\ge0$. For a sandwiched prescription $\cP$, let $w_i$ be the mass assigned to alternative $i$. The scalar restriction in the strong converse proof weights each rate by this mass and gives
\begin{equation}
 \dsc(\rho,\cA,(r_i))
 =\sup_{\alpha>1}\sup_{\cP}
 \left\{\sum_{i=1}^k w_i r_i
 -\frac{\alpha-1}{\alpha}\wt D_\alpha^{\cP}(\rho\Vert\cA)\right\}.\label{eq:individual-sc}
\end{equation}
Here $\sum_{i=1}^k w_i=1-1/\alpha$, as required by the sandwiched order. The operator-norm objective is obtained as $\alpha\to\infty$, so finite orders suffice for the supremum on states.

For the direct regime, absorb $e^x$ into the null and $e^{r_i}$ into alternative $i$. Scaling a label scales the center by that factor to its label mass. Interpolating the masses linearly along the path therefore gives the weighted testing exponent
\begin{equation}
 \cB(x,(r_i))=\inf_\gamma\max_{(\alpha,\cP)\in\gamma}
 \left\{(1-\alpha)D_\alpha^{\cP}(\rho\Vert\cA)-\alpha x-\sum_{i=1}^k w_i r_i\right\}.\label{eq:individual-bayes}
\end{equation}
Here $\alpha=w_0$ is the direct order, and $w_1,\ldots,w_k$ are the alternative masses at the path point. Nonnegative levels of $\cB$ describe the joint weak rate region. Strictly positive levels describe strict constraints with positive type-I exponent, equivalently obtained by shifting each required rate upwards. The zero type-I exponent is included separately as in Proposition~\ref{prop:direct-completion}. If all $r_i>0$, replacing $(1-\alpha)r$ by $\sum_iw_i r_i$ in the direct ratio formula gives the corresponding Hoeffding exponent. Positivity of the rates makes the terminal ratio tend to $-\infty$.

\subsection{Finite composite hypotheses on both sides}

Let $(A_i)_{i\in L}$ and $(B_j)_{j\in R}$ be lists of positive definite null and alternative operators, without normalization. A common labeled prescription determines two boundary weights. Set $W_L=A_i$ on a left-labeled arc and $W_L=I$ on a right-labeled arc. Set $W_R=I$ on a left-labeled arc and $W_R=B_j$ on a right-labeled arc. Their column and row centers are
\begin{equation}
 P=C[W_L]=R[W_L(\overline{\cdot})],\qquad Q=R[W_R].\label{eq:twoside-centers}
\end{equation}
Thus the first circle is reflected when both factors are presented as row centers. Indeed transposing a column factor of $W_L$ gives a row factor of $W_L^{\mathsf T}$. Tensoring it with a row factor of $W_R$ shows that the lifted center is $P^{\mathsf T}\otimes Q$.

Let $\alpha$ be the total mass of the left labels. The associated two-list relative entropy is
\begin{equation}
 D_\alpha^{\cP}\big((A_i)_{i\in L}\Vert(B_j)_{j\in R}\big)
 =\frac{1}{\alpha-1}\log\Tr PQ,\qquad 0\le \alpha<1.\label{eq:twoside-divergence}
\end{equation}
For a single null this is $D_\alpha^{\cP}(\rho\Vert\cA)$, because $P=\rho^\alpha$. At $\alpha=1$ the weighted expression $(1-\alpha)D_\alpha^{\cP}$ means $-\log\Tr P$. This endpoint can be nonzero when several null labels occur or the operators are unnormalized.

Use the path construction of Section~\ref{sec:paths}, starting at $(A_i,I)$ for some $i$ and ending at $(I,B_j)$ for some $j$. Each vertex retains its common prescription, left-label mass $\alpha$, and pair of centers from \eqref{eq:twoside-centers}. Along each edge, both centers are interpolated geometrically and $\alpha$ linearly with the same parameter. Limiting lifted prescriptions preserve this compatibility. The direct proof then gives the optimal two-list testing exponent
\begin{equation}
 \lim_n-\frac1n\log\min_T\left\{\sum_i\Tr A_i^{\otimes n}(I-T)+\sum_j\Tr B_j^{\otimes n}T\right\}
 =\inf_\gamma\max_{(\alpha,\cP)\in\gamma}
 (1-\alpha)D_\alpha^{\cP}\big((A_i)_{i\in L}\Vert(B_j)_{j\in R}\big).\label{eq:twoside-bayes}
\end{equation}
For finite lists, sums and worst-case errors on each side are equivalent on the exponential scale. Rates can be imposed separately by replacing $A_i$ by $e^{x_i}A_i$ and $B_j$ by $e^{r_j}B_j$. Appendix~\ref{app:singular} proves the ordered boundary extension.

For a finite null list, take the minimum success probability over its members. Let $s_{i,n}$ be the optimal success for null $i$ under the same alternative constraints. Averaging the individually optimal tests bounds the composite optimum between $(\min_i s_{i,n})/|L|$ and $\min_i s_{i,n}$. Its exponent is therefore the maximum of the single-null exponents, each given by \eqref{eq:main-SC}.

\subsection{Thresholds, strictness and additivity}

Proposition~\ref{prop:direct-completion} identifies weak attainability of $(x,r)$ with $\cB(x,r)\ge0$, without requiring continuity in $r$. For singular states a zero type-I error can occur, so the weak and strict conventions can give different values at a threshold, including finite and infinite exponents.

Tensor additivity holds for each fixed circle prescription. The subsequent suprema over orders and prescriptions, or infima over paths, need not preserve it. Additivity of the final error exponents therefore requires a separate argument.

The strict examples in Appendix~\ref{app:separation} show that a single optimized weighted geometric mean can be insufficient in all three regimes. The direct example uses a three-label circle at one intermediate vertex. The strong converse example instead uses a nested power and geometric mean. They demonstrate different ways in which the full circle family enlarges the available variational expressions.

\section*{Use of AI and computational tools}
OpenAI's ChatGPT and Codex tools were used extensively in developing this manuscript, including exploratory mathematical derivations, preparation and revision of proof arguments, literature searches, numerical checks, and drafting and editing the text and figure. Some arguments originated in AI-assisted exploration. The computational checks were implemented in Python with NumPy and SciPy. They test selected algebraic identities and finite-dimensional examples, and supplement the mathematical arguments. The accompanying source archive contains the verification scripts and records of the checks performed. Exact model identifiers were not recorded for every stage of the work.

\appendix

\section{Singular inputs}\label{app:singular}\subsection{Direct and Chernoff exponents}
To extend the weighted direct formula to semidefinite inputs, first absorb the rates into $A_i,B_j$ as in Section~\ref{sec:converse}, then replace them by $A_i+\eps I,B_j+\eps I$. Denote the resulting height by $h_\eps$. The original testing exponent is obtained by the ordered limit
\begin{equation}
 \lim_{n\to\infty}-n^{-1}\log e_n
   =-2\log h_0,\qquad h_0=\lim_{\eps\downarrow0}h_\eps .\label{eq:direct-12}
\end{equation}
The tilts remain fixed during regularization. Proposition~\ref{prop:direct-completion} is applied after taking this limit, with $-\log0=+\infty$.

\textbf{Proof.} As $\eps$ decreases, the ellipsoids, their hulls and their connecting height decrease. The regularized risk dominates $e_n$ by tensor order. Hence the unregularized exponent is at least $-2\log h_0$, which also settles $h_0=0$.

For $0<h<h_0$, take paths at height $h$ for $\eps\downarrow0$, using scaling as needed. Their compact connected images admit a Hausdorff convergent subsequence in a fixed compact ball. The limit $F$ is compact and connected, meets both original sides and lies on $\ell=h$ in $\widehat K$. Indeed the decreasing regularized hulls intersect in $\widehat K$, since the suprema of each polynomial modulus on the original sets are the limits of the regularized suprema.

Let $V_i=\operatorname{ran}M_i$. For nonempty index sets $J$ put
\[
 V_J=\bigcap_{i\in J} V_i,\qquad
 K_J=\bigcup_{i\in J}E_i,\qquad L_J=V_J\cap\widehat {K_J}.
\]
Then $\widehat K=\bigcup_J L_J$. Given $z\in\widehat K$, take $J=\{i:z\in V_i\}$. A product $g$ of linear forms vanishing on the excluded subspaces and nonzero at $z$ shows $J\ne\varnothing$. Apply the hull inequality to $g p^m$ and take $m$th roots to obtain $z\in\widehat {K_J}$.

Choose a common $c>0$ so that every $E_i$ contains the radius-$c$ ball in its own span. The derivative estimate in Lemma~\ref{lem:path-converse} applies on $\widehat {K_J}$ in directions from $V_J\cap\ker\ell$. Moreover, for $0<\lambda<1$, $\lambda z+(1-\lambda)u\in L_J$ whenever $z\in L_J$, $u\in V_J$, $\nn u\le c$, by the same affine-map argument.

Thus $\lambda F$ can be traversed between its marked endpoints by finitely many segments on $\ell=\lambda h$, each contained in one $L_J$. Indeed for fixed $z\in F$ each sufficiently close $y\in F$ shares some $L_J$ with $z$, by finiteness and closedness. The segment joining $\lambda z$ to $\lambda y$ lies in that $L_J$ by the affine-map property. Hence equivalence classes in $F$ under such finite connections after scaling are open, so there is only one. Integration as in Lemma~\ref{lem:path-converse} gives $\liminf\delta_n^{1/n}\ge\lambda h$. Let $\lambda\uparrow1$ and $h\uparrow h_0$ and use \eqref{eq:direct-7}.

\subsection{Strong converse exponent}
Write $s_n(\rho)$ for the optimal success probability and $E(\rho)$ for its exponent. First allow $\rho\ge0$, keeping the alternatives faithful and the rates nonnegative. To control the effect of replacing $\rho$ by $\rho+\varepsilon I$, put $C=\max\{d,\max_j\|\sigma_j^{-1}\|_\infty\}$. Partial tracing any $l$ identity factors of a feasible $n$-copy effect and dividing by $C^l$ gives an effect. Since $I\le C\sigma_j$, its remaining type-II probabilities are at most $e^{-nr_j}\le e^{-(n-l)r_j}$. Expanding $(\rho+\varepsilon I)^{\otimes n}$ yields
\[
 s_n(\rho)\le s_n(\rho+\varepsilon I)
 \le\sum_{l=0}^n\binom nl(C\varepsilon)^l s_{n-l}(\rho)
 \le(e^{-E(\rho)}+C\varepsilon)^n.
\]
Here $s_0=1$ and $s_m(\rho)\le e^{-mE(\rho)}$, since $E$ is the infimum of the finite-block exponents. Consequently
\[
 -\log(e^{-E(\rho)}+C\varepsilon)
 \le E(\rho+\varepsilon I)\le E(\rho),
\]
so $E(\rho+\varepsilon I)\to E(\rho)$. Each fixed-center objective increases to its value for $\rho$, which allows the limit to commute with the supremum.

Next keep $\rho$ fixed and regularize the alternatives by $\sigma_j+\varepsilon I\downarrow\sigma_j$. At each fixed $n$, a test optimal for the unregularized problem can be multiplied by a common scalar tending to one to satisfy the regularized constraints, whose thresholds are strictly positive. Thus $s_n(\sigma+\varepsilon I)\uparrow s_n(\sigma)$. The limits in $\varepsilon$ and $n$ of the negative logarithmic success rates are both infima and therefore commute. This gives the support extension through positive definite approximants.

\section{Strict separations from a single geometric mean}\label{app:separation}
\subsection{Direct and Chernoff exponents}
The binary formulas \eqref{eq:binary-C}--\eqref{eq:binary-H} also apply when the alternative $M$ is an unnormalized positive operator. We compare to the direct upper bound in \cite[Eq. (X.168)]{FrenkelEtAl2026} and the analogous Chernoff bound. The latter follows since $(S\#_tT)^{\otimes n}\le (1-t)S^{\otimes n}+tT^{\otimes n}$.

Set $a=4/5$, $b=1/5$, $Y=\left(\begin{smallmatrix}0&-i\\ i&0\end{smallmatrix}\right)$ and
\[
 S=\operatorname{diag}(a,b),\qquad
 \rho=\tfrac12(I+(a-b)Y),\qquad
 T_\eps=U_\eps S U_\eps^{\mathsf T},\qquad
 U_\eps=\begin{pmatrix}\cos\eps&-\sin\eps\\ \sin\eps&\cos\eps\end{pmatrix}.
\]
Write $M_t=S\#_t T_\eps$ and $c=-\log(9/10)$. We claim that for every sufficiently small $\eps>0$,
\begin{equation}
\begin{aligned}
 \dc(\rho,\{S,T_\eps\})&<\inf_t \dc(\rho,\{M_t\})=c,\\
 \EH^{>}(\rho,\{S,T_\eps\},c)\le\EH(\rho,\{S,T_\eps\},c)&<\inf_t \EH(\rho,\{M_t\},c)=c .
\end{aligned}\label{eq:direct-13}
\end{equation}
The first line gives the Chernoff separation, and the second gives both weak and strict direct separations. One intermediate circle vertex suffices for both. Subsection~\ref{app:explicit} supplies a specific angle.

\subsection{The geometric-mean restriction}
Every $M_t$ is real symmetric with determinant $ab$ and trace at most one. Hence $\Tr\rho^\alpha M_t^{1-\alpha}=\frac12\Tr\rho^\alpha\Tr M_t^{1-\alpha}\le f(\alpha)$, where
\[
 f(\alpha)=\tfrac12(a^\alpha+b^\alpha)(a^{1-\alpha}+b^{1-\alpha}).
\]
Indeed at fixed determinant the trace of any positive power increases with the trace, by writing the eigenvalues as $\sqrt{ab}\,e^{\pm y}$. Equality holds at $t=0$. The function $f$ has a unique minimum $1/2+\sqrt{ab}=9/10$ at $\alpha=1/2$. This proves both restricted equalities in \eqref{eq:direct-13}, since $-\log f(\alpha)\le c$ with equality at the midpoint.

\subsection{A circle perturbation}
Use the upper semicircle $E=\{e^{i\theta}:0<\theta<\pi\}$ for $S$ and the lower one for $I$. On $J=\{e^{i\theta}:2\pi/3<\theta<3\pi/4\}\subset E$ replace $S$ by $T_\eps$. Denote the resulting row center by $H_\eps$. At $\eps=0$, a row factor of the unperturbed weight is $G(z)=S^{h(z)/2}$, where
\[
 h(z)=\int_E\frac{\xi+z}{\xi-z}\,\dd m(\xi),\quad h(0)=1/2,\quad
 h(e^{i\theta})=1+\frac{i}{\pi}\log\tan(\theta/2)\quad(0<\theta<\pi).
\]
The boundary formula follows by integrating the conjugate Poisson kernel. Write $X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. Since $T'_0=(a-b)X$, factoring out $G$ gives
\[
 H'_0=S^{1/4}\left[\int_J G^{-1}(a-b)X (G^{-1})^\dagger\,\dd m\right]S^{1/4}.
\]
Indeed the row center of $G V G^\dagger$ equals $G(0)R[V]G(0)^\dagger$, and $R[I+\eps V+O(\eps^2)]=I+\eps\int V\,\dd m+O(\eps^2)$ uniformly for bounded perturbations with bounded remainder. In the row minimum the constant-to-positive-mode block is $O(\eps)$ and the positive-mode block is bounded below by $I/2$, so elimination costs $O(\eps^2)$.

The diagonal of $H'_0$ vanishes and its upper-right entry is
\[
 (a-b)(ab)^{-1/4}\int_J
 \exp\left[-\frac{i\log(a/b)}{2\pi}\log\tan(\theta/2)\right]\,\dd m.
\]
It has strictly negative imaginary part, so $\Tr\sqrt\rho\, H'_0>0$ since $\sqrt\rho$ is a positive linear combination of $I$ and $Y$.

Join $(1,I)$ to $(1/2,H_\eps)$ and then to $(0,S)$. At $\eps=0$ the overlap is $f(\alpha)$ throughout. The inverse of the positive-mode block is analytic near zero by its Neumann series. The derivative of the overlap with respect to $\eps$ is consequently continuous on both closed edges, agrees at their midpoint, and is positive near the unique minimum of $f$. On its compact complement $f$ has a strictly positive margin above $9/10$. For small positive $\eps$ the entire path therefore has overlap strictly above $9/10$. Equation~\eqref{eq:main-C} gives $\dc<c$. If $\EH(\rho,\{S,T_\eps\},c)\ge c$, simultaneous rates arbitrarily close to $(c,c)$ would imply $\dc(\rho,\{S,T_\eps\})\ge c$, a contradiction.

\subsection{An explicit rotation angle}\label{app:explicit}
Take $\eps=10^{-4}$ radians. The following analytic estimates make \eqref{eq:direct-13} explicit by bounding the overlap on both edges below by $0.9+10^{-8}$.

Write $D=H'_0$, $H_0=\sqrt S$ and $H_\eps=H_0^{1/2}(I+\eps F+R_\eps)H_0^{1/2}$. After factoring out $G$, the normalized perturbation of the boundary weight is supported on $J$ of mass $1/24$. Its norm is at most $3\eps$ and its first-order remainder at most $3\eps^2$, since $\nn{G^{-1}}_\infty^2=1/b$ there, $\nn{T'_u}_\infty=a-b$ and $\nn{T''_u}_\infty=2(a-b)$. Here all matrix norms are operator norms. The off-diagonal block from constants to positive modes has norm at most $3\eps/\sqrt{24}$ by the $L^2$ norm. Thus
\[
 \nn F_\infty\le 1/8,\quad
 \nn{R_\eps}_\infty\le\frac{\eps^2}{24}\left(3+\frac{9}{1-3\eps}\right)<0.6\eps^2,\quad
 H_\eps\ge H_0+\eps D-0.6\eps^2H_0 .
\]
Parametrize either edge from its outer endpoint $P=I$ or $P=S$ towards $H_\eps$ by $\theta=2\min(\alpha,1-\alpha)$. Put $B=P^{-1/2}H_0 P^{-1/2}$ and $\Delta=P^{-1/2}(\eps D-0.6\eps^2H_0)P^{-1/2}$. Then $-\eta B\le\Delta\le\eta B$ for $\eta=0.13\eps$. For $g(x)=x^\theta$, its Fr\'echet derivative $\mathrm Dg_B$ gives the controlled expansion
\[
 g(B+\Delta)\ge g(B)+\mathrm Dg_B[\Delta]
             -\frac{\eta^2}{1-\eta}\theta B^\theta .
\]
Indeed for $0<\theta<1$ integrate $x/(x+t)$ with weight $(\sin\pi\theta/\pi)t^{\theta-1}dt$. For $R=B+tI$, $C=R^{-1/2}\Delta R^{-1/2}$ one has $C^2\le\eta^2 R^{-1/2}BR^{-1/2}$ by factoring $\Delta=B^{1/2}ZB^{1/2}$ with $\nn Z_\infty\le\eta$. In $(I+C)^{-1}=I-C+C^2(I+C)^{-1}$ the remainder is bounded above by $C^2/(1-\eta)$. Integration gives the claim since $\mathrm Dg_B[B]=\theta B^\theta$. The endpoints are immediate.

Since $B$ is diagonal with entries $x_1,x_2\in[1/\sqrt5,\sqrt5]$, the off-diagonal entries of $\mathrm Dg_B[\Delta]$ are those of $\Delta$ multiplied by $m=(x_1^\theta-x_2^\theta)/(x_1-x_2)\ge\theta/\sqrt5$. Monotonicity and the estimate above give
\[
 \Tr\rho^\alpha(P\#_\theta H_\eps)
 \ge (1-0.62\eps^2) f(\alpha)+\eps m (a^\alpha-b^\alpha)(-\Im D_{12}).
\]
On $J$, the phase magnitude in the integral for $D_{12}$ lies between $0.12$ and $0.20$, hence $-\Im D_{12}>0.004$. For $1/4\le \alpha\le3/4$, $a^\alpha-b^\alpha>0.24$ and $m>0.22$. The linear gain exceeds $0.0002\eps$ while $f(\alpha)\le1$. Outside this interval $f(\alpha)-0.9=0.4[\cosh((\alpha-1/2)\log4)-1]>0.02$ and the linear term is nonnegative. These bounds prove the stated margin.

In particular, at this explicit angle the same path and \eqref{eq:main-C}--\eqref{eq:main-H} give
\begin{equation}
 \max\{\dc(\rho,\{S,T_\eps\}),\EH(\rho,\{S,T_\eps\},c)\}\le-\log(9/10+10^{-8})<c.
\end{equation}
For the direct bound, write $\delta=\log(1+10^{-8}/(9/10))$. The ratio at every point with $\alpha>0$ is at most $c-\delta/\alpha\le c-\delta$.

\subsection{A strong converse separation}

Let
\[
 \sigma_1=\begin{pmatrix}0.9&0\\0&0.1\end{pmatrix},\qquad
 \sigma_2=\begin{pmatrix}0.5&0.4\\0.4&0.5\end{pmatrix},\qquad
 \rho=(\sigma_1+\sigma_2)/2,\qquad r=\log(\sqrt{17}/3).
\]
For $\cA=(\sigma_1,\sigma_2)$, we compare the full circle family with the restriction to a single geometric mean at the same type-II exponent $r$.

We first evaluate a member of the full family. Take $p=2,t=1/2$ and $H_2=\sigma_1^{1/2}\#_{1/2}\sigma_2^{1/2}$. This function preserves order and respects unitary conjugation, direct sums and tensor products. Its scalar weights are $1/4,1/4$, so it is a limit of admissible circles with identity mass $1/2$ by the circle representation theorem \cite[Theorem~4.16]{CircleMeans2026}. The restricted comparison varies both $t$ and the order $p$, using $H_1=(\sigma_1\#_t\sigma_2)^\beta$ with $\beta=1-1/p$. Direct multiplication, or the defining equation $K \sigma_1^{1/2}K=\sigma_2^{-1/2}$, gives
\[
 K=H_2^{-1}=\sqrt{\frac5{21}}\begin{pmatrix}3&-1\\-1&5\end{pmatrix},
 \qquad \Tr(\rho K\rho K)=\frac{137}{105}.
\]
Thus $\dsc(\rho,\cA,r)\ge (r-\log(137/105))/2=0.02598690\ldots$. This feasible prescription supplies the lower bound for the full optimization. Its optimality is not needed.

We next bound the complete restricted family uniformly in its two parameters.
Write $M_t=\sigma_1\#_t \sigma_2$ and $g_t(\beta)=\beta r-\log\nn{M_t^{-\beta/2}\rho M_t^{-\beta/2}}_{1/(1-\beta)}$. Here $0\le t\le1$ and $0\le\beta<1$. The function is concave in $\beta$ by Schatten interpolation applied to $M_t^{-\beta/2}\rho^{1/2}$ with exponent $2/(1-\beta)$, then squaring its norm. In this interpolation argument, the imaginary powers on the boundary lines are unitary. Also $g_t(0)=0$ and differentiating the trace at zero gives $g'_t(0)=r-D(\rho\Vert M_t)$.

Let $v=\sqrt{8}/5$ and $b=\operatorname{arctanh}v$. The determinant of $M_t$ is $0.09$ and its eigenvalues are $0.3e^{\pm x}$ with $0\le x\le\log3$, since $\Tr M_t\le1$ by the arithmetic-geometric mean inequality. By Cayley--Hamilton, $M_t$ is in the linear span of $\sigma_1,\sigma_2$. With Pauli matrices $X,Z$, put $N=(X+Z)/\sqrt2$. Then $\rho=(I+vN)/2$ and $\Tr NM_t=v\Tr M_t$. Thus, writing $M_t=0.3(\cosh x\, I+\sinh x\,U)$ with $U$ a traceless Hermitian unitary, we have $\Tr\rho U=v^2\coth x$. After normalization by its trace, $M_t$ has a Bloch vector with projection $v$ along $N$, so $\tanh x\ge v$ and $x\ge b$. Equality holds at $t=1/2$ by symmetry, with $M_{1/2}=e^{-r}\rho$.

These eigenvalue and Bloch relations give
\[
 D(\rho\Vert M_t)=r+vb-v^2 x\coth x
 \ge r+vb-\tfrac25\log3=0.24124147\ldots,
\]
because $x\coth x$ is increasing. For $0\le\beta\le1/4$ this gives
\[
 g_t(\beta)\le\beta g'_t(0)\le\tfrac14(\tfrac25\log3-vb)<0.0192.
\]
At $t=0$ the derivative is strictly positive, so this restricted supremum is positive as well.

\subsection{The remaining orders}
For $\beta=1/4$, the matrices $\rho^{1/2}M_t^{-1/4}\rho^{1/2}$ all have the same determinant. Up to the factor $0.3^{-1/4}$, their traces are
\[
 \cosh(x/4)-v^2\coth x\,\sinh(x/4)
 =u-\frac{2}{25}\frac{8u^4-8u^2+1}{2u^3-u},\qquad u=\cosh(x/4).
\]
The derivative in $u$ is $(68u^6-84u^4+21u^2-2)/(25u^2(2u^2-1)^2)>0$ for $u\ge1$, as expansion in $u^2-1$ gives numerator $68(u^2-1)^3+120(u^2-1)^2+57(u^2-1)+3$. Hence the trace is minimized at $x=b$. At fixed determinant, the Schatten $4/3$ norm of a positive two-dimensional matrix increases with its trace, by writing its eigenvalues as $c e^{\pm y}$. These matrices have the same spectra as those defining $g_t(1/4)$. Thus $g_t(1/4)\le g_{1/2}(1/4)=0$. Concavity and $g_t(0)=0$ imply $g_t(\beta)\le0$ for $\beta\ge1/4$. This completes the strict comparison with the optimized geometric-mean restriction in \cite[Eq. (I.15) and Corollary V.5]{FrenkelEtAl2026}.

\section{Approximation and finite bounds}\label{app:computation}
\subsection{Finite-dimensional variational expressions}

For an arc $J=\{e^{i\theta}:a\le\theta<b\}$ carrying label $B$, its contribution to the coefficient $C_j$ in \eqref{eq:toeplitz} is
\begin{equation}
 \begin{cases}
 \dfrac{b-a}{2\pi}B^{-1},&j=0,\\[6pt]
 \dfrac{e^{-ija}-e^{-ijb}}{2\pi i j}B^{-1},&j\ne0.
 \end{cases}\label{eq:arc-integral}
\end{equation}
Thus all the coefficients used in the approximation are explicit functions of the arc endpoints and input inverses. The block at position $(a,b)$ of $T_m$ is $C_{a-b}$. Its positivity follows because its quadratic form is the integral of $f^\dagger W^{-1}f$ for the column polynomial with the corresponding coefficients.

Write $+$ for the indices $1,\ldots,m$. Minimizing this quadratic form with the constant coefficient $v$ fixed gives
\begin{equation}
 K_m=(T_m)_{00}-(T_m)_{0,+}(T_m)_{+,+}^{-1}(T_m)_{+,0},\qquad
 (f_1,\ldots,f_m)^{\mathsf T}=-(T_m)_{+,+}^{-1}(T_m)_{+,0}v.\label{eq:finite-min}
\end{equation}
This is the Schur-complement expression in \eqref{eq:toeplitz}. For matrix-valued coefficients, the same minimizer applies to every column. If $X$ denotes the stack of coefficients with $X_0=\sqrt\rho$, then for $\alpha>1$
\begin{align}
 \min_{X_1,\ldots,X_m}\Tr(X^\dagger T_m X)^\alpha
 &=\Tr(\sqrt\rho K_m\sqrt\rho)^\alpha,\label{eq:finite-trace-min}\\
 \wt Q^{\cP}_\alpha&=\inf_{m\ge0}\ \min_{X_1,\ldots,X_m}
 \|T_m^{1/2}X\|_{2\alpha}^{2\alpha}.\label{eq:convex-trace-min}
\end{align}
To see the first equality, complete the square in the positive quadratic form. Its matrix value is $\sqrt\rho K_m\sqrt\rho$ plus a positive matrix, and eigenvalue order makes the trace power at least the displayed value. The second follows by polynomial density and \eqref{eq:toeplitz-limit}. Each finite minimization is convex, since it is a positive power of a Schatten norm of an affine function of the coefficient stack. Equation~\eqref{eq:finite-min} solves it without an iterative optimization.

For direct overlaps one instead inserts the approximating center into $\Tr\rho^\alpha H$. Upper bounds on $H$ come from restricting the row minimum. Lower bounds come by inverting the upper bounds on $H^{-1}$ obtained from \eqref{eq:finite-min}. These two sequences bracket both trace expressions, with the sign of $\alpha-1$ accounted for when taking logarithms. An individual finite approximation need not itself satisfy exact tensor multiplicativity.

\subsection{Enumerating finite paths}

For finitely many chosen circle vertices, assign an edge the maximum of its tilted score. By the spectral expression below, this weight is determined by a scalar convex minimization. A graph search can then choose a path with the smallest possible largest edge weight. Increasing the finite collection of rational circle prescriptions gives upper approximations converging to the full direct exponent. The continuity estimate \eqref{eq:center-continuity} justifies rational arc endpoints. The finite-test lower bound below provides a complementary approximation in the faithful case. We do not claim a uniform dimension-independent convergence rate.

For positive definite inputs, evaluating a finite path gives an upper bound on the weighted testing exponent. The edge values needed in this search have a scalar spectral expression. On a lifted edge from $P$ to $Q$,
\[
 \Omega^\dagger(P\#_u Q)\Omega
 =\sum_j c_j\lambda_j^u,\qquad c_j=\nn{\Pi_j P^{1/2}\Omega}^2\ge0,
\]
where $P^{-1/2}QP^{-1/2}=\sum_j\lambda_j\Pi_j$. Maximizing the negative logarithmic score along the edge amounts to minimizing this positive convex sum on $[0,1]$. Thus each edge optimization is a scalar problem, while the preceding finite-dimensional minimizations bracket its vertex centers.

\subsection{A complementary bound from finite tests}
Suppose $c\overline{\mathbb B}\subseteq E_i\subseteq R_0\overline{\mathbb B}$ for all labels with $c>0$. For the lifted dimension $D=\dim_\C V$ used in the direct proof, define
\[
 P_n=(1+8nR_0/c)^{2D},\qquad L_n=\mathrm e\,[2+3\mathrm e(P_n+2)/4].
\]
Then the exponent $E$ in \eqref{eq:direct-8} satisfies
\[
 E\ \ge\ -n^{-1}\log e_n-2n^{-1}\log L_n .
\]
Indeed, choose a maximal $\eta$-separated net of a witnessing path at height $h$, where $\eta=c/(4n)$. It has at most $P_n$ points by packing in real dimension $2D$, since $\widehat K$ is contained in the outer ball by linear tests. Add the endpoints. The graph joining points at distance at most $3\eta$ connects the endpoints by continuity of the path. Scale this chain by $\lambda=n/(n+1)$. Each straight segment now lies in the hull by the affine-map property following Lemma~\ref{lem:path-converse}, since $3\lambda\eta\le(1-\lambda)c$. Its total length is at most $3\eta(P_n+2)$. The estimate in Lemma~\ref{lem:path-converse} and $\lambda^{-n}\le\mathrm e$ give $h^n\le L_n\delta_n$. Take the supremum and use \eqref{eq:direct-7}. Since $L_n$ grows polynomially at fixed dimension, \eqref{eq:direct-8} shows that this lower bound approaches $E$. Its dimension dependence can make it loose at finite $n$.

\section{Auxiliary facts}\label{app:facts}

\subsection{Polynomial-size compression of tensor powers}\label{app:compression}

We record the compression used in the strong converse proof, including the channels that realize it. Let $A$ have dimension $d$. Permutation of the $n$ tensor factors gives a unitary representation of the symmetric group on $A^{\otimes n}$. On positive operators, the commutant of this representation and each tensor power $Z^{\otimes n}$ have the decompositions
\begin{equation}
 \bigoplus_\lambda \cP(A_\lambda)\otimes I_{m_\lambda},\qquad
 Z^{\otimes n}=\bigoplus_\lambda Z_\lambda\otimes I_{m_\lambda}
\end{equation}
for every positive operator $Z$ on $A$. The decomposition is common to all $Z$ because each tensor power commutes with the permutations. The vector space of invariant operators is identified with the symmetric tensors of degree $n$ over the $d^2$-dimensional space of local matrices. Its dimension gives
\begin{equation}
 \sum_\lambda(\dim A_\lambda)^2=\binom{n+d^2-1}{d^2-1},\qquad
 D_n:=\sum_\lambda\dim A_\lambda\le\binom{n+d^2-1}{d^2-1}.\label{eq:poly-dimension}
\end{equation}
The fixed local dimension therefore gives a polynomial compressed dimension.

First average over permutations and then, in this decomposition, trace out the multiplicity spaces. The resulting channel maps every $Z^{\otimes n}$ to
\begin{equation}
 \widehat Z_n=\bigoplus_\lambda m_\lambda Z_\lambda.
\end{equation}
Conversely, pinch a compressed operator into these blocks and append $I_{m_\lambda}/m_\lambda$ to block $\lambda$. This is a channel back to the original space and maps $\widehat Z_n$ exactly to $Z^{\otimes n}$. The recovery identity applies to the specified tensor powers.

Suppose $h$ has the sum law $h(x\oplus y)=\|(h(x),h(y))\|_p$ and common scaling law $h(cx)=c^{1/p}h(x)$, including $p=\infty$. A block repeated $m$ times contributes $m^{1/p}h(x)$, which is exactly the contribution of the block with all its inputs multiplied by $m$. Applying this observation to the decomposition proves
\begin{equation}
 h(\widehat A_n;\widehat B_n)=h(A;B)^n.
\end{equation}
When a completely positive map acts between two compressed spaces, its Kraus rank can be bounded by $D_nD'_n$, the dimension of its Choi matrix. This is the polynomial loss removed by taking $n$th roots in Lemma~\ref{lem:strong-monotone}.

\subsection{Pinching and the purification argument}

If $P_1,\ldots,P_v$ are orthogonal projections summing to the identity, then for $X\ge0$
\begin{equation}
 X\le v\sum_{j=1}^vP_jXP_j.\label{eq:pinching-fact}
\end{equation}
For any vector $u$, write $X^{1/2}u=\sum_jX^{1/2}P_ju$ and apply the Cauchy--Schwarz inequality to this sum. The resulting quadratic-form bound is \eqref{eq:pinching-fact}. In the purification proof the projections record only the number of zero flags. There are $n+1$ projections, even though there are $2^n$ individual flag strings. Coherence within one flag type is retained, and its vector has squared norm $\binom nl$.

For nonnegative scalars $a_0,\ldots,a_n$ and $1\le p\le\infty$,
\begin{equation}
 \frac{\sum_{j=0}^n a_j}{n+1}\le\|(a_j)_{j=0}^n\|_p\le\sum_{j=0}^n a_j.
\end{equation}
Taking $a_j=\binom njx^jy^{n-j}$ shows that the norm used in the flag-type argument differs from $(x+y)^n$ by at most the factor $n+1$. Together with pinching, this is why purification produces a linear functional after taking tensor-power roots.

\subsection{Analytic interpolation facts used in the direct proof}

We record the analytic facts used in the direct proof in the form needed here. First, if $K\subset\C^D$ is compact, its polynomial hull agrees with its plurisubharmonic hull. The analytic-disc characterization \cite[Corollary 1.4]{DrinovecForstneric2012} says that for a hull point $z$, a fixed relatively compact neighborhood $U$ of the hull and each $\eps>0$, there is an analytic disc $f$ with $f(0)=z$, continuous on the closed disk and contained in $U$, whose boundary lies within $\eps$ of $K$ except on a set of normalized measure less than $\eps$. Using a fixed $U$ gives the uniform bound needed in Lemma~\ref{lem:ellipsoid-hull}.

Second, every holomorphic scalar function on a closed complex submanifold of a Stein domain extends holomorphically to the domain. This is the consequence of Cartan's theorem B used in Lemma~\ref{lem:holomorphic-upper} \cite{Forstneric2017}. The function on the hyperplane section is locally constant, with value zero or one on its components, so it is holomorphic there. The Cauchy estimate is applied after fixing the extension, on the two compact balanced sets. Its finite norm contributes a prefactor independent of the degree $n$.

A polynomially convex compact set has Stein neighborhoods inside every given open neighborhood. In the proof, the latter neighborhood is the interior of a slightly dilated hull. Finite polynomial separation supplies a bounded open polyhedron containing the compact hull and contained in that neighborhood. Its realization as a closed graph in a product of disks makes it Stein. Thus the neighborhood selection and the extension theorem apply in the finite-dimensional affine space used for the polynomial problem.

\end{document}